\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,textwidth=154mm,textheight=238mm,centering,headheight=14pt,headsep=6mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Rejnaldo Narkaj},pdftitle={Circular distributions and power substitutions in the Habiro ring}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\D}{\mathcal D}
\newcommand{\Pow}{\mathcal P}
\newcommand{\gbar}{\overline{\mathcal P}}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\gr}{\mathcal R}
\newcommand{\gs}{\mathcal S}
\newcommand{\cO}{\mathcal O}
\newcommand{\eps}{\varepsilon}
\newcommand{\kbar}{\overline{\F}_p}
\newcommand{\kb}{\mathfrak b}
\newcommand{\Layer}{\mathcal F}
\newcommand{\Ram}{\mathcal B}
\newcommand{\Greal}{\mathcal G}
\newcommand{\Mred}{\mathcal N}
\newcommand{\Lamt}{\Lambda_t}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\cha}{char}

\allowdisplaybreaks[1]
\title[Circular distributions and Habiro units]{Circular distributions and power substitutions in the Habiro ring}
\begin{document}
\begin{abstract}
Let \(V\) be the group of units of the integral Habiro ring with value one and derivative zero at \(1\). We characterize the closed subgroup \(\D\) obtained by lifting products of normalized cyclotomic blocks. A unit in \(V\) belongs to \(\D\) precisely when its values satisfy the distribution law at every nonidentity root of unity for every prime. Equivalently, each cyclic reduction belongs to the Hoechsmann factor of the full cyclic group. The proof recovers integral Taylor coefficients from cyclic reductions and establishes a local span theorem in cyclotomic towers, including at the prime two. The subgroup \(\D\) is a topological direct factor of \(V\), and \(V/\D\) is a countable product of infinite cyclic groups. The group \(\Pow\) generated by all positive power substitutions of \(\D\) is neither closed nor dense in \(V\). We construct a class of order three in \(V/\gbar\) and detect it at cyclic order \(74\).
\end{abstract}
\maketitle\enlargethispage{3pt}

\section{Introduction}\label{intro}

Evaluating an element of the Habiro ring at a root of unity forgets all its derivatives there. Taking the evaluations at \emph{every} root recovers the element by Habiro's injectivity theorem \cite[Theorem~6.2]{H}. A different question arises for a subgroup of units. If a unit agrees at each finite set of roots with some member of the subgroup, can one arrange agreement to any prescribed orders of vanishing? The approximating unit may change with the finite set. Injectivity alone gives no control over such a family.

We prove that agreement on values suffices for the closure of \emph{every} subgroup of normalized units (Proposition~\ref{recovery}). We then apply this principle twice. First we characterize a group of compatible products of cyclotomic blocks by a distribution law. Next we enlarge this group by all positive power substitutions and determine an obstruction to density.

\subsection{The two reductions}
Write \(P_n=\prod_{s=1}^n(q^s-1)\) and give the integral Habiro ring
\[
  H=\varprojlim_n R_n,\qquad R_n=\Z[q]/(P_n)
\]
the inverse limit topology of the discrete rings \(R_n\). We write \(\pi_n\) for the projection. The factor \(q^M-1\) of \(P_M\) also gives a continuous reduction
\[
  \rho_M:H\longrightarrow S_M=\Z[q]/(q^M-1)=\Z[C_M],
\]
where \(C_M\) is cyclic with generator \(q\). Over \(\C\), \(S_M\) records values at roots of unity. In \(R_n\), a root of order \(d\le n\) occurs with multiplicity \(\lfloor n/d\rfloor\). One must therefore also control derivatives.

Put \(V=\{v\in H^\times:v(1)=1,\ v'(1)=0\}\). For coprime positive \(a,b\), set
\[
 [a]_q=\frac{1-q^a}{1-q},\qquad
 F_{a,b}=\frac{[ab]_q}{[a]_q[b]_q},\qquad
 B_{a,b}=q^{-t_{a,b}}F_{a,b},\qquad t_{a,b}=\frac{(a-1)(b-1)}2 .
\]
A pair is admissible at \(n\ge2\) if also \((ab,n!)=1\). Let \(D_n^0\subset R_n^\times\) be generated by the corresponding \(B_{a,b}\). Our object is
\[
 \D=\varprojlim_{n\ge2}D_n^0\subset V,\qquad L=V/\D .
\]
Subgroups carry the induced topology and quotients the quotient topology. The pairs may vary with \(n\). If \(a,b>1\), the block vanishes at a primitive \(ab\)-th root and is never a unit of \(H\).
Habiro conjectured that every unit of \(H\) is a signed monomial \cite[Conjecture~7.1]{H}. The companion paper \cite[Theorems~A and~B]{Units} constructs a counterexample and determines the topological isomorphism type of \(V\). It also gives obstructions to lifting arbitrary units from one level to the next \cite[Proposition~C]{Units}. The question here is which units belong to the particular subgroup \(\D\). We recall the normalized lifting identity in Lemma~\ref{lift} so that the proofs can be read independently.

\subsection{Main results}
The polynomials \(F_{a,b}\) occur in \cite[p.~778, item~(2)]{MS}. Their normalization has a useful interpretation in the cyclic group rings.
For \(M\ge2\) let \(W(C_M)\subset S_M^\times\) be generated by the \(B_{a,b}\) with \((a,b)=(ab,M)=1\) and \(a,b\) odd. This is Hoechsmann's factor attached to the full group \(C_M\), as explained in Section~\ref{hoe}. Use \(W(C_1)=W(C_2)=1\). All topologies at one level are discrete.

\begin{theorem}[Distribution criterion]\label{distribution}
For a normalized unit \(v\in V\) the following conditions are equivalent.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item[(i)] \(v\in\D\).
\item[(ii)] \(\prod_{\omega^p=1}v(\omega q)=v(q^p)\) in \(H\) for each prime \(p\).
\item[(iii)] \(\prod_{\xi^p=\eta}v(\xi)=v(\eta)\) for every prime \(p\) and every root of unity \(\eta\ne1\).
\item[(iv)] \(\rho_M(v)\in W(C_M)\) for every \(M\ge2\).
\end{enumerate}
\end{theorem}

The product in (ii) descends to an element of \(H\). The passage from (iv) to (i) is a special case of the subgroup closure criterion in Proposition~\ref{recovery}. The arithmetic content of the theorem is the passage from (iii) to (iv). At each prime \(p\) we first obtain compatible local exponents for the orders divisible by \(p\). We then extend their value equations to all orders greater than one. To recover an integral exponent at order \(M\), we impose the value equations at all nontrivial divisors of \(M\). Example~\ref{order55} illustrates the failure of uniqueness at a single primitive root.

For \(m\ge1\) write \(\psi_m f(q)=f(q^m)\) and \(\tau f(q)=f(-q)\). These substitutions are continuous on \(H\), since \(P_n(q)\) divides both \(P_n(q^m)\) and \(P_{2n}(-q)\). They preserve \(V\) by Lemma~\ref{sym}. Write
\[
             \Pow=\langle\psi_m\D:m\ge1\rangle\le V .
\]
An element of \(\Pow\) is a finite product. For the closure we allow the finite set of indices to vary with the level.

\begin{theorem}[Positive power substitutions]\label{powers}
With the closure taken in \(V\),
\[
 \D\ \subsetneq\ \Pow\ \subsetneq\ \gbar\ \subsetneq\ V .
\]
There exists \(v_0\in V\) with \(v_0^3\in\gbar\) and \(\rho_{74}(v_0)\notin\rho_{74}(\Pow)\).
\end{theorem}

Thus \(v_0\) represents a class of order three in \(V/\gbar\). The finite index three for the Hoechsmann units, including trivial units, at order \(74\) was already known \cite[pp.~442, 449, Table~2]{FGP}. Two lifting problems intervene between this finite computation and the assertion about \(V\). The transfer in Lemma~\ref{transfer} extends the cyclic class to a compatible family. Proposition~\ref{torsioncomp} realizes the family in the Habiro quotient by comparing torsion at fixed exponent.

The intersection of \(\D\) with its image under \(q\mapsto -q\) is trivial \cite[Theorem~E]{Units}. Thus the sign substitution gives an injection into \(L\). The topology on its image is strictly coarser than the original topology on \(\D\).

\begin{theorem}[Sign substitution]\label{sign}
The map
\(j:\D\to L,\ d\mapsto d(-q)\D\), is a continuous injection. Its inverse on its image is discontinuous and \(j(\D)\) is not closed. In fact \([\overline{j(\D)}:j(\D)]=2^{\aleph_0}\).
\end{theorem}

\begin{theorem}[Topological splitting]\label{splitting}
There are noncanonical topological isomorphisms
\[
 V/\D\simeq\prod_{j\ge1}\Z,\qquad
 V\simeq\D\times\prod_{j\ge1}\Z
\]
with the given subgroup as the first factor. Every algebraic complement is closed. None contains the whole subgroup \(\{d(-q):d\in\D\}\).
\end{theorem}

The first factor in this splitting is prescribed, but the choice of a complement is not canonical. In particular \(V/\D\) is torsion-free. The class of order three in Theorem~\ref{powers} appears only after taking the further quotient by \(\gbar/\D\).

\subsection{Relation to the literature}
The Habiro ring of a number field and its modules are studied by Garoufalidis, Scholze, Wheeler and Zagier \cite{GSWZ}. For the integers the cyclic reductions used here take values in the finite stages of the cyclotomic ring
\(\mathcal C_{\Z}=\varprojlim_M S_M\)
of Bouis and Gazda \cite[Introduction and Examples~2.23(1)]{BG}, where the limit is ordered by divisibility. Our closure criterion concerns the induced maps on multiplicative subgroups. The finite direct product decomposition due to Hoechsmann \cite{Hoe} explains the difference between the two applications. At order \(M\), \(\D\) gives the single factor \(W(C_M)\), while \(\Pow\) gives all the factors belonging to subgroups of \(C_M\).

Condition (iii) belongs to the theory of distributions studied by Burns and Seo \cite{BS} and Bullach, Burns, Daoud and Seo \cite{BBDS}. The latter prove Coleman's conjecture for distributions with congruences. We assume that a single normalized Habiro unit supplies the values. Its integral representatives give the congruences at auxiliary primes. With standard primitive roots the congruence involves inverse Frobenius, as Example~\ref{twist} shows. We prove the required local statement directly, using the rational main conjecture over \(\Q\), Coleman's local theory and an Euler system of units. The integral step uses the full tower before any projection by characters. This lets us keep the factor \(1+c\), with \(c\) complex conjugation, even at two.

\subsection{Organization}
Section~\ref{cyclic} treats cyclic reduction. Section~\ref{laws} proves Theorem~\ref{distribution} subject to Theorem~\ref{local}, which is established in Sections~\ref{towers}--\ref{saturation}. The sign map is studied in Section~\ref{jets}, and Section~\ref{split} deduces Theorem~\ref{splitting}. Section~\ref{powersec} proves Theorem~\ref{powers} using cyclic reduction, Baire category and a comparison of torsion via completions. It is independent of the local theorem. Appendices~\ref{A} and~\ref{B} study the disappearance of finite-level torsion.

\section{Cyclic reductions and integral jets}\label{cyclic}
The rings \(R_n,S_M\) are free of finite rank over \(\Z\) by monicity. In both, \(q\) is invertible by the constant term of the defining polynomial. For \(n\ge2\) evaluation and first derivative at \(1\) are defined on \(R_n\). On \(S_M\) the derivative is defined modulo \(M\), since a multiple of \(q^M-1\) has derivative divisible by \(M\) at \(1\).

\subsection{Finite jets}
Let \(J_n\) be the kernel of evaluation at all roots of order at most \(n\) in \(R_n\). It is generated by the image of \(\prod_{d\le n}\Phi_d(q)\), by division by this monic polynomial. Thus \(J_n^n=0\). For \(n\ge2\) the map
\begin{equation}
 \lambda_n(1+x)=(n-1)!\sum_{i=1}^{n-1}(-1)^{i+1}x^i/i,\quad x\in J_n,
 \label{elog}
\end{equation}
is an injective homomorphism to the additive group of \(R_n\), by the formal logarithm over \(\Q\) and torsion-freeness. It takes \(1+(J_n\cap hR_n)\) into \(hR_n\) for each integer \(h\ge2\). The image of \(R_n^\times\) under evaluation lies in a finite product of groups of cyclotomic integer units. These are finitely generated by Dirichlet's unit theorem. The kernel \(1+J_n\) is finitely generated by \eqref{elog}. Thus \(R_n^\times\) is finitely generated.

\begin{lemma}\label{depthlemma}
For \(n,h\ge2\) the reduction \(\pi_n\bmod h\) factors through \(S_M\) for every \(M\) divisible by
\begin{equation}
              M(n,h)=n!\,h\,(n-1)!. \label{depth}
\end{equation}
\end{lemma}

\begin{proof}
We have \(x=q^{n!}-1\in J_n\), and \(h\mid\binom{h(n-1)!}{i}\) for \(1\le i<n\), by extracting the factor \(h(n-1)!/i\). Expanding \((1+x)^{h(n-1)!}\) gives \(q^{M(n,h)}=1\) in \(R_n/hR_n\). Consequently \(\pi_n\bmod h\) factors through \(S_M\) for every multiple \(M\) of \eqref{depth}. Here \(M\ge n\), so a polynomial at level \(M\) represents both reductions. Since \(\bigcap_{h\ge2}hR_n=0\), the \(\rho_M\) in any cofinal family for divisibility separate points of \(H\).
\end{proof}

\begin{proposition}[Closure by cyclic reductions]\label{recovery}
For every subgroup \(B\le V\),
\begin{equation}
  \overline B=\{v\in V:\rho_M(v)\in\rho_M(B)\ \text{for all }M\ge2\}.
  \label{closure}
\end{equation}
\end{proposition}

\begin{proof}
One inclusion follows from discreteness. Conversely, fix \(v\) on the right and \(n\ge2\) and for each \(h\ge2\) choose an element of \(B\) matching \(v\) at \(M=M(n,h)\). Write \(d_h\in B^{(n)}=\pi_n(B)\) for its projection, and \(v_n=\pi_n(v)\). By \eqref{depth} and divisibility of \(M\) by each \(d\le n\),
\[
          d_h\equiv v_n\bmod hR_n,\qquad
          d_h(\eta)=v_n(\eta)\quad(\ord\eta\le n).
\]
Put \(M_B=\lambda_n(B^{(n)}\cap(1+J_n))\). By \eqref{elog}, \(\lambda_n(v_n/d_h)\in hR_n\). These elements have the same class in \(R_n/M_B\) because \(d_h/d_2\in B^{(n)}\cap(1+J_n)\). That class lies in \(\bigcap_{h\ge2}h(R_n/M_B)=0\), by finite generation. Divisibility kills the free coordinates, and we may take \(h\) divisible by the torsion exponent. Injectivity gives \(v_n/d_2\in B^{(n)}\), hence \(v_n\in B^{(n)}\). This holds for every \(n\), proving \eqref{closure}.
\end{proof}

\begin{lemma}\label{sym}
Every \(v\in V\) satisfies \(v(q^{-1})=v(q)\), \(v(-1)=1\) and \(v'(-1)=0\). The group \(V_n=\pi_n(V)\) is free abelian of finite rank for every \(n\ge2\).
\end{lemma}

\begin{proof}
Inversion acts continuously because \(P_n(q^{-1})=(-1)^nq^{-n(n+1)/2}P_n(q)\).
If \(u=\sum_{i=0}^{M-1}c_iq^i\in S_M\) has modulus one at all \(M\)-th roots, orthogonality gives \(\sum_i c_i^2=1\). Hence \(u=\pm q^j\). The conditions \(u(1)=1\) and \(u'(1)=0\bmod M\) force \(u=1\). Apply this to the cyclic reductions of \(v(q)/v(q^{-1})\) for \(v\in V\). Joint detection gives
\[
                 v(q)=v(q^{-1}).
\]
In particular its values at roots are real. Also \(v(-1)=1\) by reduction to \(S_2\), since both values are signs. Differentiating the symmetry at \(-1\) gives \(v'(-1)=0\).
If \(u\in V_n\) is torsion, it has derivative zero at \(1\) and its image in each \(S_d\) for \(2\le d\le n\) has finite order. By the preceding modulus argument all these images are \(1\). Hence \(u\in1+J_n\) and \eqref{elog} gives \(u=1\). Thus \(V_n\) is free abelian of finite rank.
\end{proof}

\subsection{Lifting blocks}
For later use we recall the normalized form of the construction in \cite[Sections~2 and~5]{Units}.
For \((a,b)=1\) cyclotomic factorization gives
\[
 F_{a,b}=\prod_{\substack{d\mid ab\\ d\nmid a,\ d\nmid b}}\Phi_d(q).
\]
It is reciprocal of degree \(2t_{a,b}\), with \(F_{a,b}(1)=1\), hence \(F'_{a,b}(1)=t_{a,b}\). The product of its values over primitive roots of order \(d>1\) prime to \(ab\) is \(1\), since raising to \(a,b,ab\) permutes those roots. For an admissible pair the determinant of multiplication by \(F_{a,b}\) on \(R_n\) is therefore \(1\), counting each order with multiplicity \(\lfloor n/d\rfloor\). This proves invertibility, and \(B_{a,b}\) has the prescribed normalization. The same determinant argument applies to \(S_M\) when \((ab,M)=1\).

\begin{lemma}\label{lift}
For every \(n\ge2\) the transition \(D_{n+1}^0\to D_n^0\) is onto. Consequently \(\pi_n(\D)=D_n^0\subset V_n\).
\end{lemma}

\begin{proof}
An admissible pair at \(n\) remains admissible unless \(p=n+1\) is prime and divides \(ab\). Interchange \(a,b\) so \(p\mid a\). Then \(p\nmid b\). Take
\[
 a_j=a+jbn!,\quad w_j=(-1)^{j-1}\binom nj,\qquad 1\le j\le n .
\]
Each \((a_j,b)\) is admissible at \(n+1\). The shift preserves coprimality with \(b\) and \(n!\), and \(a_j\equiv jbn!\ne0\bmod p\). We claim
\begin{equation}
       B_{a,b}=\prod_{j=1}^n B_{a_j,b}^{w_j}\quad\text{in }R_n. \label{weights}
\end{equation}
Set \(a_0=a\). At a root \(\xi\) of order \(d\le n\), use the local parameter \(q=\xi e^z\) and write \(W_x(z)=e^{-(b-1)z/2}[b]_{xe^z}\). Since \(b\) is odd, \(t_{a_j,b}\equiv t_{a,b}\bmod n!\), and
\[
 B_{a_j,b}(\xi e^z)=\xi^{-t_{a,b}}W_{\xi^a}(a_jz)/W_\xi(z).
\]
The constant is independent of \(j\) and nonzero. After division by it the logarithmic coefficient of degree \(h\ge1\) is polynomial in \(j\) of degree at most \(h\). The \(n\)-th finite difference vanishes for \(h<n\), and \(\sum w_j=1\). This proves equality through all degrees below \(\lfloor n/d\rfloor\), hence in \(R_n\otimes\C\) and in \(R_n\). Successive lifts give a unit of \(H\) since the inverses are compatible. Normalization is detected at level two.
\end{proof}

\subsection{The factors of a cyclic group ring}\label{hoe}
Write \(G_M=(\Z/M\Z)^\times\), \(G_M^+=G_M/\langle-1\rangle\), and let \(I_M\) be the augmentation ideal of \(\Z[G_M^+]\). A group basis element is written \([a]\), distinct from the polynomial \([a]_q\). In \(S_M^\times\) put \(U_1=\{u:u(1)=1\}\) and \(U_2=\{u\in U_1:u'(1)=0\bmod M\}\). The homomorphism \(u\mapsto q^{u'(1)}\) splits off \(C_M\) from \(U_1\).
For \(M>2\), Hoechsmann \cite[Lemma 1.2, Theorem 2.2, Proposition 2.3 and Definition 2.4]{Hoe} identifies
\[
 w_M:I_M^2\xrightarrow{\sim} W(C_M)\subset U_2,\qquad
 ([a]-1)([b]-1)\longmapsto B_{a,b}.
\]
To see the normalization explicitly, choose positive, odd, coprime representatives \(a,b\) of the given classes. Such representatives exist by the Chinese remainder theorem. Then choose \(c>0\) with \(ac=1+kM\). In \(S_M\) one has
\[
       F_{a,b}=[a]_{q^b}[c]_{q^a}-k[M]_q .
\]
The values agree at every nonidentity root and the augmentation is \(1\). This is the unit of \cite[(13)]{Hoe} before projection to \(U_2\). Its derivative at \(1\) gives \(t_{a,b}\bmod M\). This calculation also works at even order.

\begin{proposition}\label{images}
For \(M\ge2\) one has
\[
 \rho_M(\D)=W(C_M),\qquad
 \rho_M\big(\langle\psi_j\D:j\ge1\rangle\big)=
 Y(C_M)=\prod_{C\le C_M}W(C).
\]
The product is internal and direct. Each \(W(C)\) is embedded using the inclusion of the subgroup \(C\le C_M\).
\end{proposition}

\begin{proof}
For the first equality, a representative at level \(N\ge M\) gives the first inclusion. Conversely choose lifts of the two classes modulo \(M\) prime to \(N!\), using the Chinese remainder theorem at the primes not dividing \(M\). After choosing \(a\), also impose \(b\equiv1\bmod a\). These admissible blocks lift by Lemma~\ref{lift}. Changing the positive odd representatives by multiples of \(M\) leaves the nonidentity values unchanged. In fact
\[
 t_{a',b'}-t_{a,b}=(a'-a)(b'-1)/2+(b'-b)(a-1)/2
\]
is a multiple of \(M\), including at even orders. The augmentations are both one. For the second equality, substitution factors through \(S_{M/(M,j)}\) followed by the inclusion on the generator \(q^j\). This realizes precisely the factor on \(\langle q^j\rangle\). Directness is \cite[Theorem 2.5]{Hoe}.
\end{proof}

Since \(I_M/I_M^2\) is generated by the image of the finite group under \([a]\mapsto [a]-1\), the rank of \(W(C_M)\) is \(|G_M^+|-1\). Thus at \(M=10\) the factors of orders 10 and 5 both have rank one. The full product has rank two. The construction on all subgroups also appears in \cite[Theorem 3.3 and Propositions 3.5, 3.7]{MS} after applying \(u\mapsto q^{-u'(1)}u\) to their augmentation-one group.
The group \(\D\) is closed by its defining level conditions. Proposition~\ref{recovery} therefore proves the equivalence of (i) and (iv) in Theorem~\ref{distribution}.

\section{From the distribution law to cyclic units}\label{laws}
\subsection{Products and norms}
The key identity for a block with odd parameters prime to \(r\) is
\begin{equation}
               \prod_{\eta^r=1} B_{a,b}(\eta q)=B_{a,b}(q^r).
               \label{blockdist}
\end{equation}
Raising to \(a,b,ab\) permutes the \(r\)-th roots of unity, and the even integer \(t_{a,b}\) removes the possible sign. The identity holds as a rational function, hence at all points where the block is regular.
For each prime \(p\) and \(n\ge1\) there is a homomorphism
\[
 R_{pn}^\times\longrightarrow R_n^\times,\qquad
 f\longmapsto C_p(f)=\frac{\prod_{\omega^p=1} f(\omega q)}{f(q^p)} .
\]
The factors with index divisible by \(p\) in \(P_{pn}(\omega q)\) give \(P_n(q^p)\), a multiple of \(P_n(q)\). The product of substituted polynomial representatives is integral by Galois invariance. Division by the monic \(P_n\) shows that the resulting congruences descend from cyclotomic integers to \(\Z\). Inverses descend in the same way. These maps are compatible in \(n\), giving the meaning of (ii).

For a block admissible at \(pn\), the identity \eqref{blockdist} with \(r=p\) applies as \(p\nmid ab\) and \(t_{a,b}\) is even. This proves (i) \(\Rightarrow\) (ii). Evaluation at any \(p\)-th root of \(\eta\) gives (iii). Conversely, (iii) gives \(C_p(v)(\xi)=1\) whenever \(\xi^p\ne1\). If \(\xi^p=1\), this value is the norm of \(v(\zeta_p)\) to \(\Q\). For odd \(p\) it is a positive unit by conjugate pairing. For \(p=2\) it equals \(v(-1)=1\). Thus (iii) implies (ii) by joint detection.
Fix \(v\) satisfying (iii), write \(f(\xi)=v(\xi)\), let \(\zeta_m=\exp(2\pi i/m)\), \(F_m=\Q(\zeta_m)\) and set \(f_m=v(\zeta_m)\) for \(m>1\). The values are real global units. Evaluation is Galois equivariant, since each value is computed from an integral polynomial. Iterating (iii) gives the distribution law for every positive exponent, since intermediate roots above \(\eta\ne1\) remain different from 1.

Our convention for a distribution is the one in \cite[Section 2.1]{BS}. All roots except \(1\) are in its domain.
Let \(E'_m=\mathcal O_{F_m}^{\times}\), except that \(E'_m=\mathcal O_{F_m}[1/\ell]^\times\) when \(m\) is a power of a prime \(\ell\). Put \(\eps_m=(1-\zeta_m)(1-\zeta_m^{-1})\). For a prime \(\ell\) the field norm satisfies
\begin{equation}
 \Nm_{F_{m\ell}/F_m}(f_{m\ell})=
 \begin{cases}
 f_m&\ell\mid m,\\
 f_m^{1-\Fr_\ell^{-1}}&\ell\nmid m ,
 \end{cases} \label{eq:norm}
\end{equation}
where \(\Fr_\ell\) acts by the power \(\ell\) on \(\mu_m\) in the second case. All the lifts are primitive when \(\ell\mid m\). Otherwise the lift already in \(\mu_m\) is \(\zeta_m^{\ell^{-1}\bmod m}\) and is omitted from the norm. The same formula holds for \(1-\zeta_m\) and for \(\eps_m\). When \(\ell=2\) and \(m\) is odd, \(F_{2m}=F_m\), so the norm in \eqref{eq:norm} is the identity. The omitted lift is still essential.
We abbreviate \(1-\zeta_m\) to \(\delta_m\) and write \(c\) for complex conjugation.
If \(\ell\nmid m\) and \(\mathfrak l\) lies over \(\ell\), then
\[
        f_{m\ell}\equiv v(\zeta_m^{\ell^{-1}\bmod m})
                    =f_m^{\Fr_\ell^{-1}}\pmod{\mathfrak l}.
\]
The two arguments differ by a factor in \(\mu_\ell\) and the same polynomial represents \(v\) at both. This also proves \(v(\omega\eta)\equiv v(\eta)\) for \(\omega^\ell=1\) and \(\eta\) of order \(m\).

\begin{example}[The Frobenius convention]\label{twist}
Take \(m=7,\ \ell=3\). Lift \(B=B_{23,37}\) at level 21 to a member of \(\D\). In \(\mathbb F_3[q]/(\Phi_7)\), direct reduction gives
\[
 B(q)=q^{-396}\frac{1+q^2}{1+q}=-q^5+q^4+q^3-q^2-1,\qquad
 B(q^5)-B(q)=-1.
\]
Thus \(\zeta_{21}\) reduces to \(\zeta_7^5\), and replacing \(f_7^{\Fr_3^{-1}}\) by \(f_7\) fails even for these lifted blocks.
\end{example}

\subsection{The local theorem}
The following is the arithmetic input to the converse. We use additive notation for tensor products of multiplicative groups.
\begin{theorem}[Compatible local exponents]\label{local}
Let \(v\in V\) satisfy condition \textup{(iii)} of Theorem~\ref{distribution}. For every prime \(p\) there is a family of coefficients \(b_{p,m}\in\Z_p[G_m^+]\), indexed by the integers \(m>1\) divisible by \(p\), such that
\begin{equation}
 2 f_m=b_{p,m}\eps_m\quad\text{in }\Z_p\otimes_{\Z} E'_m
                       \quad (p\mid m).                     \label{eq:localexponent}
\end{equation}
For \(m\mid m'\) with \(p\mid m\), the map induced by projection sends \(b_{p,m'}\) to \(b_{p,m}\).
\end{theorem}

The action on \(\eps_m\) is independent of the lift from \(G_m^+\) since \(c\) fixes \(\eps_m\). Sections~\ref{towers}--\ref{saturation} prove this statement. The factor two in \eqref{eq:localexponent} comes from \(1+c\). For a single block the corresponding identity reads
\(B_{a,b}(\zeta_m)^2=\eps_m^{([a]-1)([b]-1)}\)
for coprime odd \(a,b\) with \((ab,m)=1\). Applying this identity to a product of admissible blocks at a level at least \(m\) gives the individual equation for a member of \(\D\). We now use compatibility to reach the orders prime to the coefficient prime.
The multiples of \(p\) are cofinal, so project from \(pm\) to define \(b_{p,m}\) also when \(p\nmid m\). The common augmentation is zero. At \(m=p\) for odd \(p\), or \(m=4\) for \(p=2\), the absolute norm of \(\eps_m\) is \(p^2\), whereas \(f_m\) is a unit. Apply the \(p\)-valuation of the norm in \eqref{eq:localexponent} and use that \(\Z_p\) is torsion-free.
To establish the value equations at the remaining orders we use an auxiliary-prime argument related to \cite[Proposition 2.3(i)]{BBDS}.

\begin{lemma}\label{allorders}
For the projected coefficients, the equality in \eqref{eq:localexponent} holds for every \(m>1\).
\end{lemma}

\begin{proof}
Fix a coefficient prime \(p\). Write \(\mathcal E_m=\mathcal O_{F_m}^{\times}\), and let \(\mathcal E_m^{++}\) be the subgroup of totally positive units in the maximal real subfield. For every \(m>1\) set
\[
 z_m=2 f_m-b_{p,m}\eps_m\ \in\ \Z_p\otimes \mathcal E_m^{++}
          \ \subseteq\ \Z_p\otimes \mathcal E_m .
\]
Here \(f_m^2\) is totally positive. The augmentation-zero term is a sum of multiples of ratios of conjugates of \(\eps_m\), which are totally positive units. For \((a,m)=1\) this follows from \([a]_{\zeta_m}[b]_{\zeta_m^a}=1\) when \(ab\equiv1\bmod m\). The inclusions into the tensor products with \(\mathcal E_m\) and \(E'_m\) are injective by flatness. The \(z_m\) satisfy \eqref{eq:norm} additively, have zero absolute norm in additive notation, and vanish when \(p\mid m\).
Fix \(p\nmid m\), \(\sigma\in G_m\) and an arbitrarily large integer \(h\ge1\). There is a prime \(\ell\nmid mp\) with \(\Fr_\ell=\sigma\) on \(F_m\) and \(p^h\mid\ord_\ell(p)\). To see this take
\[
 A=\Q(\mu_{p^{h+2}}),\qquad
 B=A(p^{1/e}),\qquad e=p\ \text{for odd }p,\quad e=4\ \text{for }p=2 .
\]
The real radical generates a nonnormal field over \(\Q\) by Eisenstein's criterion and the existence of nonreal conjugates. Hence it is outside \(A\). The Galois extension \(B/\Q\) ramifies only at \(p\) at finite places by the discriminants of the two defining polynomials, and \(B\) is disjoint from \(F_m\), since their intersection is unramified at every finite prime and hence trivial by Minkowski's bound. Apply Chebotarev \cite[Ch.~VII, (13.4)]{Neu} with \(\sigma\) and a nonidentity member of \(\operatorname{Gal}(B/A)\). Every conjugate of the latter fixes \(\mu_{p^{h+2}}\) and moves every root of \(X^e-p\). Thus \(\ell\equiv1\bmod p^{h+2}\) and \(p\) is not an \(e\)-th power modulo \(\ell\). For odd \(p\) a generator of the cyclic group of order \(\ell-1\) therefore expresses \(p\) as a power with exponent prime to \(p\).

For \(p=2\), \(i,\sqrt2\in\Q(\mu_8)\subset A\), so \([B:A]=2\). The nonidentity element changes the sign of each of the four roots. Thus \(2\) is a square modulo \(\ell\) and fails to be a fourth power. Its exponent relative to a generator is \(2\bmod4\), giving
\[
          v_2(\ord_\ell(2))=v_2(\ell-1)-1\ge h+1 .
\]
Applying \eqref{eq:norm} at \(m\ell\) with the prime \(p\) shows that \(\Fr_p\) fixes \(z_{m\ell}\), because \(z_{pm\ell}=0\). Let \(C=\langle\Fr_p^{|G_m|}\rangle\) in \(\operatorname{Gal}(F_{m\ell}/F_m)\). Its order is divisible by \(p^{h-v_p(|G_m|)}\) for \(h\ge v_p(|G_m|)\), as seen on \(\mu_\ell\).

Flatness commutes with the finite system of kernels defining invariants. Thus \(z_{m\ell}\) comes from the tensor product of the units of \(F_{m\ell}^C\). Its norm to \(F_m\) belongs to \(|C|(\Z_p\otimes \mathcal E_m)\) by transitivity. By \eqref{eq:norm} this norm is the fixed element \((1-\sigma^{-1})z_m\). Separatedness of the finitely generated \(\Z_p\)-module gives zero as \(h\) grows. Hence \(z_m\) is invariant under every \(\sigma\). Its zero norm now gives \(|G_m|z_m=0\). Since \(\mathcal E_m^{++}\) is torsion-free, this proves \eqref{eq:localexponent} for \emph{all} \(m>1\).
\end{proof}

\subsection{Integral exponents}
At a fixed order \(M>1\), write \(X_d\) for the projection of \(X\in\Q[G_M^+]\) to \(\Q[G_d^+]\) for \(1<d\mid M\).

\begin{lemma}\label{unique}
The rational linear system
\begin{equation}
    \aug X=0,\qquad X_d\eps_d=2 f_d\text{ in }\Q\otimes E'_d
                     \quad(1<d\mid M).                      \label{eq:divisors}
\end{equation}
has a unique solution, which belongs to \(\Z[G_M^+]\).
\end{lemma}

\begin{proof}
For each \(p\), Lemma~\ref{allorders} gives the solution \(b_{p,M}\) over \(\Q_p\). Row reduction gives consistency over \(\Q\). To prove uniqueness, clear denominators in a rational solution of the homogeneous system. Denote the resulting integral coefficients by \(y_a\). The equations for all divisors, together with their conjugates, imply for every \(\xi^M=1\), \(\xi\ne1\),
\[
         \prod_{[a]\in G_M^+}\big((1-\xi^a)(1-\xi^{-a})\big)^{y_a}=1 .
\]
Each product is torsion and totally positive, which explains the exact equality. For \(M>2\), place the coefficient \(y_a\) on both \(a\) and \(-a\) in \(G_M\). These symmetric exponents sum to zero. Franz's independence lemma \cite{Franz}, in the form of \cite[Lemma~1.3]{Hoe} or \cite[Lemma~2.39]{Lu}, gives \(y_a=0\) for every class. For \(M=2\) the augmentation alone suffices.
Uniqueness persists under extension of scalars. The solution of \eqref{eq:divisors} therefore agrees with \(b_{p,M}\) for every \(p\), so has integral coefficients. Write it as \(X_M\). Projection and uniqueness make the \(X_M\) compatible. In particular \eqref{eq:divisors} for these integral elements gives equality up to torsion in \(E'_d\). As both sides represent totally positive elements, the equality is exact.
\end{proof}

\begin{example}[The role of proper divisors]\label{order55}
At \(M=55\) put \(H_0=\ker(G_{55}^+\to G_5^+)\). The nonzero element \(Y=(\sum_{h\in H_0}[h])([2]-1)\) has augmentation zero. It kills \(\eps_{55}\) in additive notation, because representatives fixing \(F_5\) give the relative norm and \(11\equiv1\bmod5\) in \eqref{eq:norm}. But \(Y_5=10([2]-1)\) does not kill \(\eps_5\), since \(|1-\zeta_5^2|>|1-\zeta_5|\). Checking only the primitive roots of order \(55\) would miss this obstruction to uniqueness.
\end{example}

\begin{proof}[Completion of the proof of Theorem~\ref{distribution}]
It remains to show that (iii) implies (iv).
For comparison see \cite[Lemma 5.1 and Proposition 5.2]{Hoe}. We work directly with the absolute values, without first choosing a symmetric representative. Fix \(M>2\), let \(g=\rho_M(v)\), and write \(X_M=\sum x_a[a]\) with one positive odd representative per class. In \(\overline S_M=\Z[q]/([M]_q)\) form
\[
             Q=\prod_a [a]_q^{x_a}.
\]
Each factor is a unit since \([a]_q[c]_{q^a}=[ac]_q=1\) in \(\overline S_M\) when \(ac\equiv1\bmod M\). By \eqref{eq:divisors} and augmentation zero, for every \(\xi^M=1\), \(\xi\ne1\),
\[
             |Q(\xi)|^2=\prod_a|1-\xi^a|^{2x_a}
                          = |g(\xi)|^2 .
\]
Represent \(Q/g\) in \(\overline S_M\) by \(\sum_{i=0}^{M-1} c_iq^i\) with integral coefficients. Orthogonality after deleting the value at \(1\) gives
\[
           M-1=M\sum_i c_i^2-\Big(\sum_i c_i\Big)^2
                  =\sum_{i<j}(c_i-c_j)^2.
\]
If the minimum occurs \(r\) times, \(1\le r<M\), the last sum is at least \(r(M-r)\ge M-1\). Equality forces \(r=1\) or \(M-1\), with the two coefficient values differing by one. Subtracting a multiple of \([M]_q\) shows \(Q/g=\pm q^j\) in \(\overline S_M\). This treats all divisors simultaneously.
Evaluation at \(1\) on \(\overline S_M\) takes values in \(\Z/M\Z\). Since \(g(1)=1\), the previous calculation gives
\[
                   \prod_a a^{x_a}\equiv\pm1\bmod M .
\]
The map \(G_M^+\to I_M/I_M^2,\ [a]\mapsto [a]-1\), is additive on products. Thus \(X_M=\sum_a x_a([a]-1)\) lies in \(I_M^2\). Write
\[
 X_M=\sum_i e_i([a_i]-1)([b_i]-1),\qquad
       w=\prod_i B_{a_i,b_i}^{e_i}\in W(C_M),
\]
choosing the representatives as in Section~\ref{hoe}. At each nonidentity \(M\)-th root the squared absolute value of a block is
\[
       \frac{|1-\xi^{a_i b_i}|^2|1-\xi|^2}
            {|1-\xi^{a_i}|^2|1-\xi^{b_i}|^2}.
\]
It follows from \eqref{eq:divisors} that \(|w(\xi)|=|g(\xi)|\). At \(1\) both are \(1\). Thus \(w/g\in S_M\) has modulus one at all roots and lies in \(U_2\). The modulus argument in Lemma~\ref{sym} gives \(w=g\), as required. At order two the only normalized unit is 1.
\end{proof}

\begin{example}[Normalization at order eight]\label{even}
In \(S_8\), \(F_{5,7}=q^4\), since \([5]_{q^{-1}}=q^{-4}[5]_q\) and \([5]_q\) is nonzero at every eighth root. Here \(t_{5,7}=12\), so \(B_{5,7}=1\). The vanishing of \(2t_{5,7}\bmod8\) would not determine the normalizing power.
\end{example}

\section{Cyclotomic towers and finite-layer control}\label{towers}
We begin the proof of Theorem~\ref{local}. Throughout Sections~\ref{towers}--\ref{saturation}, \(v\) is a single normalized Habiro unit satisfying (iii), and \(f_m,\delta_m,\eps_m,E'_m\) have the meanings fixed in Section~\ref{laws}. In particular the norm formula \eqref{eq:norm} holds for both \(f_m\) and \(\delta_m\).

\subsection{The coefficient ring and the two towers}
Fix \(p\nmid t\), \(t\ge1\). Put \(e=1\) for odd \(p\) and \(e=2\) for \(p=2\). For \(n\ge0\), use
\[
 h=e+n,\quad m_n=tp^h,\quad \Layer_n=F_{m_n},\quad K_n=\Layer_n^+,\quad \Greal_n=\Gal(K_n/\Q).
\]
Write \(U=\mu_{p-1}(\Z_p)\) for odd \(p\) and \(U=\{\pm1\}\) for \(p=2\). We have
\[
 \varprojlim \Greal_n=\Delta_t\times\Gamma,\qquad
 \Delta_t=\big((\Z/t\Z)^\times\times U\big)/\langle(-1,-1)\rangle,\qquad
 \Gamma=1+p^e\Z_p.
\]
Use the trivial group for \((\Z/1)^\times\). Set \(\gamma=1+p^e\) in \(\Gamma\), \(T=[\gamma]-1\), \(\omega_n=(1+T)^{p^n}-1\), \(\Lamt=\Z_p[\Delta_t][[T]]\). Then \(\Lamt/(\omega_n)=\Z_p[\Greal_n]\).

Let \([x]\) denote a class modulo roots of unity. Both towers
\[
 u_t=([f_{m_n}])_n,\qquad d_t=([\delta_{m_n}])_n
\]
lie in the norm limit of the \(p\)-adified groups of \(p\)-units of \(\Layer_n\) modulo roots. Conjugation fixes both since \(\overline{\delta_m}/\delta_m=-\zeta_m^{-1}\). Hence their spans carry \(\Lamt\)-actions. At \(t=1\), \(\delta_{m_n}\) is a uniformizer. At \(t>1\) it is a unit.
We first prove \(u_t\in\Lamt[1/p]d_t\), with one denominator for the whole tower at fixed \(p,t\). We then prove the \(p\)-saturation of this line using the full fields. For background on cyclotomic towers see \cite{Wa,Lg}.

\subsection{Units and ideal classes}
Write \(\Delta=\Delta_t\). Put \(E_n=\Z_p\otimes\cO_{K_n}^\times\),
\(\Cl_n=\Cl(K_n)\{p\}\) for the ordinary \(p\)-class group. Write \(E=\varprojlim E_n\) and \(X=\varprojlim \Cl_n\), with both limits taken under norms. Here a \(p\)-adified group means its tensor product with \(\Z_p\). The elements \(f_{m_n}\) define \(b\in E\) because the real norms on them equal the full relative norms. For a character \(\chi\) of \(\Delta\), use
\[
 O=\Z_p[\chi(\Delta)],\quad Y_\chi=O\otimes_{\Z_p[\Delta]}Y,\quad
 \Lambda=O[[T]],\quad S=\Lambda[1/p],\quad B_n=\Lambda/(\omega_n).
\]
Evaluation sends \([a]\) to \(\chi(a)\). The ring \(S\) is a PID by localization of the two-dimensional regular local factorial ring \(\Lambda\). Its elements have bounded denominators. For a module \(Y\) we write \(Y(\chi)=Y_\chi[1/p]\). Rational character quotients are exact by semisimplicity. Until the treatment of the trivial character in Section~\ref{change}, we take \(\chi\ne1\).
We will use two maps at level \(n\), one on class groups and one on all global units. Their errors must be bounded by elements independent of \(n\). The first comes from a presentation of \(X\) by inertia. The second requires control of ambiguous classes.

\subsection{The ordinary class module}
No prime away from \(p\) ramifies in the real tower, and each prime above \(p\) is totally ramified. The wild factor acts through inertia and has trivial intersection with simultaneous conjugation. Write \(\mathcal H_n\) for the ordinary Hilbert \(p\)-class field of \(K_n\). By base change \(\mathcal H_n K_m\subseteq\mathcal H_m\) for \(m\ge n\). Total ramification gives \(\mathcal H_n\cap K_\infty=K_n\), so the restriction maps identified with ideal norms are onto. With \(\mathcal H=\bigcup\mathcal H_n\), class field theory identifies \(X\) with \(\Gal(\mathcal H/K_\infty)\).

In \(\mathfrak G=\Gal(\mathcal H/K_0)\), inertia at any chosen prime over \(p\) maps isomorphically to \(\Gamma\). It maps onto by total ramification, and its intersection with \(X\) is trivial by restriction to all \(\mathcal H_n\). Choose the lift \(\sigma\) of \(\gamma\) from one such inertia group. This splits \(\mathfrak G\). For each prime of \(K_0\) over \(p\), choose a lift from its inertia, say \(x_i\sigma\), \(x_i\in X\) in additive notation. Include \(x_1=0\). Put
\[
   Y_0=TX+\sum_i\Z_p x_i,\qquad \nu_n=\omega_n/T .
\]
Over \(K_n\), abelianization kills \(\omega_n X\). Killing inertia also imposes \(\sigma^{p^n}=1\) and kills \(\nu_n x_i\) since
\((x_i\sigma)^{p^n}=(\nu_n x_i)\sigma^{p^n}\).

Other inertia groups above these primes are conjugate over \(K_n\). As \(\mathcal H_n\) is already present, the maximal abelian everywhere unramified quotient is exactly
\[
 \Cl_n=X/\nu_nY_0 .
\]
The abelianization of \(\mathfrak G\) is \(X/TX\times\Gamma\). It is a quotient of the abelian pro-\(p\) Galois group unramified away from \(p\) and infinity over \(K_0\). The latter is finitely generated of \(\Z_p\)-rank one by the finite class field sequence and abelian Leopoldt \cite[Theorem~1.5.21]{Sh}. The local rank is \([K_0:\Q]\) and the global rank is one less. Hence \(X/TX\) is finite. The compact Nakayama lemma \cite[Lemma~2.6.5]{Sh} gives finite generation over \(\Z_p[[T]]\), and localization at \((T)\) followed by Nakayama gives torsion. The same argument applies to the character quotient since its \(T\)-coinvariants are still finite.
Choose a pseudo-isomorphism
\[
        X_\chi\longrightarrow\bigoplus_{i=1}^{k}\Lambda/(g_i),
                 \qquad g=\prod_{i=1}^k g_i ,
\]
using the structure theorem for finitely generated torsion Iwasawa modules \cite[Ch.~13]{Wa}. Its kernel and cokernel are finite. In particular \(\cha_S X(\chi)=(g)\).

\begin{lemma}[Finite class coordinates]\label{classes}
The kernels of \(X/\omega_n X\to\Cl_n\) have bounded order independently of \(n\). Each \(g_i\) acts injectively on \(B_n\). For some \(a\ge0\), independent of \(n\), there are equivariant maps
\begin{equation}
 \tau_n:\Cl_n\longrightarrow\bigoplus_i B_n/(g_i),
 \qquad p^a\operatorname{coker}\tau_n=0                       \label{eq:slots}
\end{equation}
where the action on the target is by evaluation at \(\chi\).
\end{lemma}

\begin{proof}
We have \(TX\subseteq Y_0\subseteq X\), so \(Y_0/TX\) is a subgroup of the finite group \(X/TX\). The identity \(\omega_n=T\nu_n\) gives the surjection
\[
 Y_0/TX \longrightarrow \nu_nY_0/\omega_nX
     =\ker(X/\omega_nX\longrightarrow\Cl_n),\qquad
             y+TX\longmapsto\nu_ny+\omega_n X .
\]
This gives the uniform bound. Since \(\Cl_n\) is finite, so is \(X/\omega_nX\). The structure theorem also gives finiteness of \(X[\omega_n]\). The ascending chain \(X[\omega_n]\) stabilizes by Noetherianity, so a fixed \(p^{b_0}\) kills all these kernels. The group \(X_\chi/\omega_n X_\chi\) is a quotient of the finite \(X/\omega_nX\). Passing through the pseudo-isomorphism and inverting \(p\) shows that each \(g_i\) is coprime to every \(\omega_n\) over \(S\). Multiplication by \(g_i\) is injective on the \(O\)-free \(B_n\), since it becomes invertible on \(B_n[1/p]\).
Project the chosen pseudo-isomorphism modulo \(\omega_n\). Its cokernel is killed by a fixed power of \(p\). Right exactness on passing to \(\chi\) shows that the kernel of \(X_\chi/\omega_n X_\chi\to (\Cl_n)_\chi\) is still killed by a fixed power of \(p\). Multiplying the projected map by this power gives the required map
with a uniform cokernel bound, after increasing \(a\) to absorb both losses. The map to a character quotient is onto because \(\Z_p[\Delta]\to O\) is onto.
\end{proof}

\subsection{Ambiguous ideal classes}
Fix \(m\ge n\), \(J=\Gal(K_m/K_n)\) and \(N=\omega_m/\omega_n\), using \(N=1\) if \(m=n\). Extension \(j:\Cl_n\to \Cl_m\) is induced by \(N\) on \(X\) since extending a norm is the group sum. If \(Nx\in\nu_mY_0\), then \(N(x-\nu_n y)=0\) for some \(y\in Y_0\). Since \(N\mid\omega_m\), the difference belongs to \(X[\omega_m]\). Hence \(p^{b_0}\ker j=0\). For a class fixed by \(J\), a lift \(x\) satisfies \(\omega_n x=\nu_m y\), whence \(\nu_n(Tx-Ny)=0\). Now \(\nu_n\mid\omega_n\), so the same bound on \(X[\omega_n]\) gives
\begin{equation}
                 p^{b_0}T(\Cl_m^J/j\Cl_n)=0 .                         \label{eq:ambiguous}
\end{equation}
Both bounds are uniform even when \(p\mid|\Delta|\).

\begin{lemma}[Control of units]\label{unitcontrol}
The element \(Q=p^{b_0}T^2\) kills the kernel and cokernel of
\begin{equation}
                         E/\omega_nE\longrightarrow E_n .       \label{eq:unitmap}
\end{equation}
\end{lemma}

\begin{proof}
Flatness allows us to tensor the ideal and unit sequences in the following cyclic calculations with \(\Z_p\).
At \(K_m/K_n\), cyclic cohomology and Hilbert~90 \cite[Ch.~IV, (3.5)]{Neu} identify the norm kernel on unit coinvariants with invariant principal ideals modulo extended principal ideals. Invariant ideals modulo extended ideals are generated by primes above \(p\), fixed by \(\Gamma\). After applying \(T\), the only obstruction is in \(\ker j\). Thus \(p^{b_0}T\) kills this norm kernel.

For the cokernel, a unit of \(K_n\) acted on by \(T\) is locally a field norm everywhere. Away from \(p\) this follows from unramifiedness and real places stay real. At primes above \(p\), local reciprocity \cite[Ch.~V, (1.3), (1.7)]{Neu} gives trivial \(\Gamma\)-action on local norm quotients since all extensions are abelian and the primes are fixed. The cyclic Hasse norm theorem \cite[Ch.~VI, (4.5)]{Neu} gives a global field norm. Field norms that are units, modulo norms of units, are a quotient of \(\Cl_m^J/j\Cl_n\) after \(p\)-adification. For \(\sigma\) generating \(J\), send an invariant class with \(I^{\sigma-1}=(z)\) to the norm of \(z\) modulo unit norms. Changes of representative, of the principal generator or of the extended ideal leave the image unchanged. Conversely the ideal of any element whose norm is a unit has ideal norm one and is \(I^{\sigma-1}\), orbit by orbit. Equation \eqref{eq:ambiguous} now gives the bound \(Q\).

For \eqref{eq:unitmap}, lift \(Q\) times a given unit by norms from arbitrarily high levels. Compactness gives a compatible lift. For a coherent sequence vanishing at \(n\), its \(m\)-th term after multiplication by \(Q\) is in \(\omega_n E_m\) by the kernel bound. Preimages can again be made compatible by compactness, since a finite set of requirements is solved by norming a preimage from its highest layer.
\end{proof}

\subsection{The unit coordinate}
\begin{lemma}\label{rankone}
The \(S\)-module \(E(\chi)\) is free of rank one. There is a \(\Lambda\)-linear map \(\alpha:E_\chi\to\Lambda\) inducing an isomorphism after inverting \(p\).
\end{lemma}
\begin{proof}
The finite generation of \(E\) over \(\Z_p[[T]]\) follows from the semilocal Coleman sequence and abelian Leopoldt. We give those details in Section~\ref{coleman}, independently of the present lemma.
First, \(E[1/p]\) has no torsion over \(\Z_p[[T]][1/p]\). If a nonzero series annihilates a sequence, it has only finitely many zeros of the form \(\psi(\gamma)-1\), where \(\psi\) ranges over finite-order characters of \(\Gamma\), by Weierstrass preparation. In each rational finite layer the sequence is therefore supported on a fixed finite set of characters. Their common kernel contains \(\Gamma^{p^r}\) for some \(r\).

Clear the scalar denominator of the sequence and multiply by two to kill torsion in the real units at all finite levels. Its terms above layer \(r\) are now invariant under \(\Gal(K_m/K_r)\), hence extended from \(E_r\) by flatness of \(\Z_p\). Taking norms down to a fixed level \(n\ge r\) makes that term divisible by \(p^{m-n}\) for every \(m\ge n\). It vanishes. By rational character decomposition the same torsion-freeness holds over \(S\) on the \(\chi\)-component, taking a product of coefficient conjugates of an annihilator if needed.

A finitely generated torsion-free \(S\)-module is free. To read its rank choose a nontrivial character \(\psi\) of \(\Gamma/\Gamma^{p^n}\) and extend scalars to a splitting field. On \((\chi,\psi)\) the annihilator \(Q\) in \eqref{eq:unitmap} is invertible. This component at level \(n\) thus computes the rank. It has dimension one by the Dirichlet unit theorem \cite[Ch.~I, (7.4)]{Neu}, since the rational representation of the units of the totally real Galois field \(K_n\) is the regular representation minus the trivial representation.
Fix a basis coordinate on this free module and clear its denominators on finitely many generators of \(E_\chi\). The resulting map is \(\alpha\).
\end{proof}

For \(z\in E_n\) choose a lift \(w\in E\) of \(Qz\). Define
\begin{equation}
 \theta_n(z)=Q\alpha(w_\chi)\bmod\omega_n,\qquad
 \theta_n(y_n)=Q^2\alpha(y_\chi)\bmod\omega_n\quad(y\in E).       \label{eq:thetacoord}
\end{equation}
The kernel bound proves independence of the lift. The resulting map \(E_n\to B_n\) is \(\Z_p[\Greal_n]\)-linear. This construction applies to the actual starting unit of the descent.

\section{The characteristic ideal of a primitive circular line}\label{comparison}
We work at the minimal prime-to-\(p\) conductor. Write \(\chi=\chi_t\chi_U\) on the full finite group \(\mathcal A_t\times U\), where \(\mathcal A_t=(\Z/t\Z)^\times\). Assume that \(\chi_t\) is primitive of conductor \(t\), allowing \(t=1\). For full-field modules the notation \(Y(\chi)\) refers to the inflated even character of this full group.

\subsection{The global sequence}
Write \(\mathcal U\) for the limit of the products of local principal units above \(p\) in the full fields \(\Layer_n\). Let \(Y\) be the Galois group of the maximal abelian pro-\(p\) extension of \(K_\infty=\bigcup K_n\) unramified outside \(p\) and infinity. We claim an exact sequence
\begin{equation}
  0\longrightarrow E(\chi)\longrightarrow\mathcal U(\chi)
   \longrightarrow Y(\chi)\longrightarrow X(\chi)\longrightarrow0 .
   \label{eq:cft}
\end{equation}
First require real places to split. At each real layer the ordinary class field exact sequence \cite[Ch.~VI, (5.5)--(5.6), (6.9)]{Neu} has these terms, with completed local units of \(K_n\). One obtains this sequence from the ray class sequences with moduli supported above \(p\) and no infinite part, by taking the \(p\)-primary parts and then the limit \cite[Ch.~V, (1.7), (3.5)--(3.6), Example~3.9]{Mi}. Leopoldt for finite abelian fields gives injectivity at the left. The finite residue-field groups have order prime to \(p\). Taking limits preserves exactness for compact modules by the finite intersection property. The middle Galois maps are restrictions, corresponding to norms under reciprocity. The union of the finite-layer maximal abelian pro-\(p\) extensions contains \(K_\infty\) and gives the required extension there. Every finite abelian \(p\)-extension upstairs descends with its group to a sufficiently high layer by descending the minimal polynomial of a primitive element and expressions for all its conjugates in that element. Irreducibility over the union implies irreducibility over this layer. Away from \(p\) the tower is unramified, so ramification cannot be lost. Real places stay real. Allowing ramification at infinity changes the group only by a closed subgroup annihilated by two, generated topologically by real inertia. This subgroup disappears after inverting \(p\) at two and is already zero for odd \(p\).

Extension and norm between real and full local units have composites \(2\) and \(1+c\). They commute with the vertical maps by disjointness over each real lower field. On the even part after inversion these give the identification used in \eqref{eq:cft}.

\subsection{The rational main conjecture}
The character \(\chi\) is even and nontrivial. Let \(\omega:\Z_p^\times\to U\) be the finite factor, also at two, so \(a=\omega(a)\langle a\rangle\) with \(\langle a\rangle\in\Gamma\). Distinguish the group generator \(\gamma\) from its cyclotomic value \(\kappa=1+p^e\). Identify Dirichlet characters with arithmetic Galois characters. All group actions on Galois modules are by left conjugation. Thus the action on the Artin symbol at a prime sends it to the Artin symbol at the translated prime. The character quotient after inversion agrees with the eigenspace where \(\sigma\) acts by \(\chi(\sigma)\), by finite semisimplicity and scalar extension.
The initial real field \(K_0\) is disjoint from the cyclotomic \(\Z_p\)-extension \(\Q_\infty\) of \(\Q\), by the product decomposition of Section~\ref{towers}. Thus the fixed field \(N=K_0^{\ker\chi}\) is totally real and \(N\cap\Q_\infty=\Q\). This is precisely type S. Passing from \(N\) to \(K_0\) preserves the rational characteristic polynomial on the inflated character by \cite[Proposition~1]{Gr}. This statement allows \(p\)-power order in the finite Galois group.
We use the rational main conjecture over \(\Q\) for even one-dimensional characters of type S, including \(p=2\), in the formulation of \cite{W} recorded in \cite[pp.~45--47, especially Remark~A.4(a)]{K}. It asserts that \(Y(\chi)\) is torsion with
\begin{equation}
  \cha_S Y(\chi)=(G_\chi(T)),\qquad
  G_\chi(\kappa^s-1)=L_p(1-s,\chi).                              \label{eq:mainconj}
\end{equation}
The formulation in \cite{K} compares distinguished polynomials for \(\gamma-1\). This gives equality of ideals in \(S\) by Weierstrass preparation. The interpolation denominator in \cite{K} is one since \(\chi\ne1\) is of type S. For the case \(p=2\) see also \cite[Theorem~4.2 and Remarks~4.3, 4.5]{DN}.

For every nontrivial finite character \(\psi\) of \(\Gamma\), the type W twist formula \cite[(3)--(4)]{Gr} and interpolation at \(s=1\) \cite[p.~45]{K} give
\begin{equation}
 G_\chi(\kappa\psi(\gamma)-1)
   =L_p(0,\chi\psi)=L(0,\chi\omega^{-1}\psi)
   =-B_{1,\chi\omega^{-1}\psi}.                                 \label{eq:twist}
\end{equation}
Here \(\chi\psi\) is still nontrivial on the finite factor. The odd character \(\chi\omega^{-1}\psi\) is ramified at \(p\), so no Euler factor remains. At its conductor \(m\), \(B_{1,\lambda}=m^{-1}\sum_{a=1}^m a\lambda(a)\) for such a character. We will compare the two series at exactly these arguments.

The comparison is over the ring of power series with bounded denominators. After clearing a common denominator, Weierstrass preparation \cite[Theorem~2.2.3 and Corollary~2.2.6]{Sh} shows that a nonzero series has only finitely many zeros of positive valuation, even for arguments approaching the boundary of the open unit disc.

\subsection{The Coleman map}\label{coleman}
We use the norm and interpolation theory of Coleman \cite{Col} in the semilocal form of Greither \cite[pp.~461--462]{G}.
Let \(\mathcal O=\Z_p\otimes\Z[\zeta_t]\), a product of unramified integer rings. For a new local variable \(X_{\rm loc}\), put \(Z=1-X_{\rm loc}\), \(D=-Z\,d/dZ\). Write \(\varphi\) for coefficient Frobenius together with \(Z\mapsto Z^p\). We use the local exact sequence of \cite[Theorem~2.6, Corollary~2.7, Lemma~2.9 and Proposition~2.10]{G}, valid also at two,
\begin{equation}
 0\longrightarrow \Ram\longrightarrow \mathcal U
   \xrightarrow{\ \mathcal L\ }\mathcal V(1)
   \longrightarrow \Ram\longrightarrow0,\quad
 \Ram=\bigoplus_{\mathfrak p\mid p\text{ in } F_t}\Z_p(1).           \label{eq:colemanexact}
\end{equation}
The primes in \(\Ram\) are permuted. Here \(\mathcal L(y)=(1-\varphi)D\log f_y\) for the Coleman series normalized by
\(f_y(\zeta_{p^{e+n}})=\Fr_p^{\,n}(y_n)\) in the \(Z\) variable. Here \(\Fr_p\) acts only on the unramified coefficients, whereas \(\varphi\) also sends \(Z\) to \(Z^p\). The series is evaluated on principal units, using the canonical pro-\(p\) projection of any local unit.

The module \(\mathcal V\) consists of the completed span of the \(Z^a\), \(a\in\Z_p^\times\), with coefficients in \(\mathcal O\). The parametrization by the completed group ring is faithful. Reduce modulo \(Z^{p^r}-1\) for every \(r\). The powers with exponents from \(0\) to \(p^r-1\) are a basis by monic Weierstrass division, so all finite projections of a relation vanish. In the twisted module a wild unit \(a\) acts by substitution \(Z\mapsto Z^a\) and multiplication by \(a\). This explains why the variable in \eqref{eq:twist} includes \(\kappa\).
For \(p=2\), the two factors in the norm of \(Z\) give \(Z(-Z)=-Z^2\). The coherent generator in each local kernel factor is \(-Z\). This sign leaves \(D\log\) unchanged. At level \(n\), the root has order \(p^{e+n}\) and the coefficient Frobenius occurs to the power \(n\), as in \cite[p.~461]{G}. With the indexing \(i+1=e+n\) of \cite[Lemma~2.9]{G}, the power becomes \(n+e-1\). Applying \(\Fr_p^{1-e}\) to the coefficients of a series in the latter convention gives our normalization. This operation commutes with \(D\) and \(\varphi\). For the untwisted exact sequence, including at two, see \cite[pp.~147--148, equations (21)--(22)]{BF} with \(r=1\), \(N_0=t\) and \(1+X=Z\). The identity \(D\varphi=p\varphi D\) gives \(D(1-\varphi/p)\log f_y=(1-\varphi)D\log f_y\). On \(\mathcal V\), the map \(D\) is invertible since it multiplies the coefficient of \(Z^a\) by the unit \(-a\) for \(a\in\Z_p^\times\).
Thus \(\mathcal V(1)\) is finitely generated over \(\Z_p[[\Gamma]]\). The end terms are finite over \(\Z_p\), so \(\mathcal U\) is finitely generated over \(\Z_p[[\Gamma]]\) by Noetherianity. The same holds for \(E\) by extension and abelian Leopoldt.

The rational coefficient representation is regular by normal basis. The projection of \(\zeta_t\) spans its \(\chi_t\)-part by the nonzero primitive Gauss sum, using \(1\) if \(t=1\). Taking the \(\chi_U\omega^{-1}\)-part before twisting leaves the free \(S\)-module \(\mathcal V(1)(\chi)\) on the projected \(\zeta_t Z\). The twist on the wild variable acts by the automorphism \(1+T\mapsto\kappa(1+T)\) of the bounded series ring.

\subsection{A primitive circular unit}\label{primitive}
Write \(h=e+n\). For \(t>1\), put \(y_n=1-\zeta_t^{p^{-n}}\zeta_{p^h}\), with the exponent computed modulo \(t\). The root \(\zeta_{tp^h}\) has components \(\zeta_t^{p^{-h}}\) and \(\zeta_{p^h}^{t^{-1}}\), by the Chinese remainder theorem. Thus \(y_n\) is a fixed Galois translate of \(\delta_{tp^h}\) by the pair \((p^e\bmod t,t\in\Z_p^\times)\). For \(t=1\), a nontrivial even character requires \(p\) odd. Choose \(a>0\) prime to \(p\) with \(\chi_U(\omega(a))\ne1\) and put \(y_n=(1-\zeta_{p^h}^a)/(1-\zeta_{p^h})\). Both sequences consist of ordinary units and satisfy vertical norm compatibility. Put \(c_n'=\Nm_{\Layer_n/K_n}y_n\), \(c'=(c_n')_n\). These are real circular units in the sense of Sinnott \cite[p.~202]{Sin}.

The relevant series for the logarithmic derivative are
\[
  1-\zeta_t Z\quad(t>1),\qquad (1-Z^a)/(1-Z)\quad(t=1).
\]
To work in principal units, raise series and sequence to a common exponent of \((\mathcal O/p)^\times\), then divide the derivative by that prime-to-\(p\) exponent. The series interpolate the stated values and the Coleman norm identity follows by multiplying over the \(p\)-th roots of unity.

\begin{proposition}\label{line}
With these choices the primitive circular line satisfies
\begin{equation}
             \cha_S(E(\chi)/Sc'_\chi)=\cha_S X(\chi)=(g).
             \label{lineeq}
\end{equation}
In particular \(\alpha(c'_\chi)S=gS\).
\end{proposition}
\begin{proof}
Let \(H_\chi(T)\) be the coordinate of \(\mathcal L(y)\) in the basis of Section~\ref{coleman}. Take \(\psi\) of exact order \(p^n\), \(n\ge1\). Then \(\lambda=\chi\omega^{-1}\psi\) is primitive of conductor \(m=tp^h\), since the top wild subgroup acts nontrivially. Put \(w=\zeta_t\zeta_{p^h}\). Evaluate at \(Z=\zeta_{p^h}\) and project to \(\lambda\) on the untwisted additive representation of \(F_m\) after scalar extension. Write \(e_\lambda=|\Gal(F_m/\Q)|^{-1}\sum_\sigma\lambda(\sigma)^{-1}[\sigma]\).
\begin{equation}
 e_\lambda w\ne0,\qquad
 e_\lambda\bigl(\mathcal L(y)|_{Z=\zeta_{p^h}}\bigr)
   =H_\chi(\kappa\psi(\gamma)-1)\,e_\lambda w.                   \label{eq:fourier}
\end{equation}
The first assertion is the nonvanishing of the primitive Gauss sum \cite[Lemmas~4.1.17--4.1.18]{Sh}. On the finite factor, twisting changes the character \(\lambda|_{\mathcal A_t\times U}\) to \(\chi\). On the wild generator the twisted action is \(\kappa\) times the untwisted action. This gives \eqref{eq:fourier} first on group elements, then by continuity. This projection is taken over a splitting field at the chosen finite level.

The Galois action on the root \(w\) multiplies exponents. Thus \(e_\lambda w^b=\lambda(b)e_\lambda w\) when \((b,m)=1\). The inverse character in the idempotent gives this direction of evaluation.
For the \(w\) in \eqref{eq:fourier}, both \(w\) and \(w^p\) differ from one. Differentiating a geometric sum at each of them gives
\[
 J(w)=\frac{w}{1-w}-\frac{w^p}{1-w^p}
       =-\frac{1}{m}\sum_{\substack{1\le b\le m\\p\nmid b}} b w^b.
\]
If \((b,t)>1\), primitivity of \(\chi_t\) supplies a tame automorphism fixing \(w^b\) but with nontrivial \(\lambda\)-value, so \(e_\lambda w^b=0\). The other terms give
\(e_\lambda J(w)=-B_{1,\lambda} e_\lambda w\).

For \(t>1\) the left member of \eqref{eq:fourier} is \(e_\lambda J(w)\) by the displayed Coleman series. At \(t=1\) it is
\(e_\lambda(a J(w^a)-J(w))=(a\lambda(a)-1)e_\lambda J(w)\).
Write \(a=\omega(a)\kappa^z\), \(z\in\Z_p\). The series
\[
       P_a(T)=\chi_U(\omega(a))(1+T)^z-1
\]
takes the value \(a\lambda(a)-1\) at \(T=\kappa\psi(\gamma)-1\). Its constant term is a unit, since the nonidentity root has order prime to \(p\). Equations \eqref{eq:twist} and \eqref{eq:fourier}, at infinitely many distinct arguments of positive valuation, now give
\[
  H_\chi=G_\chi\quad(t>1),\qquad H_\chi=P_aG_\chi\quad(t=1).
\]
The nonvanishing at zero of the primitive odd Dirichlet \(L\)-values in \eqref{eq:twist} gives \(G_\chi\ne0\) \cite[Theorem~4.1.20 and Corollary~4.1.22]{Sh}.
The image of \(c'\) on the even part has coordinate \(2H_\chi\). Thus its span is a free line disjoint from the kernel of \eqref{eq:colemanexact}. Taking the quotient gives
\begin{equation}
 0\to \Ram(\chi)\to\mathcal U(\chi)/Sc'_\chi
       \to S/(G_\chi)\to \Ram(\chi)\to0 .                          \label{eq:quotientline}
\end{equation}
The end terms are torsion since \(\gamma\) acts there by \(\kappa\). Multiplicativity cancels their characteristic ideals. We obtain \((G_\chi)\) for the middle quotient.
Put \(J=\mathcal U(\chi)/E(\chi)\). By \eqref{eq:cft}, \(J\) is a submodule of \(Y(\chi)\). The characteristic ideals of \(\mathcal U(\chi)/Sc'_\chi\) and \(Y(\chi)\) are respectively
\[
   \cha_S(E(\chi)/Sc'_\chi)\,\cha_S J,\qquad
   \cha_S J\,\cha_S X(\chi).
\]
Both ideals equal \((G_\chi)\) by \eqref{eq:mainconj} and \eqref{eq:quotientline}. Cancelling the nonzero ideal \(\cha_S J\) gives \eqref{lineeq}. The final assertion follows from Lemma~\ref{rankone}.
\end{proof}

\begin{example}[Both end terms can occur]\label{ends}
At \(p=2,t=7\) and \(\chi([b,w])=(\tfrac b7)w\), the two terms can both be nonzero, with \(T-4\) acting by zero. The tame decomposition group \(\langle2\rangle\) is the order-three kernel of the quadratic character modulo seven. The permutation representation contains that character once and the twist supplies \(w\). Each end therefore contributes \(S/(T-4)\).
\end{example}

\section{Descent along auxiliary primes}\label{descent}
We continue at minimal tame conductor. We will show that the evaluation sequence \(b\in E\) has \(b_\chi\in Sc'_\chi\). In view of Proposition~\ref{line}, it suffices to prove a divisibility in \(S\). We use the Euler system method of Kolyvagin \cite{Kol} and Rubin \cite[Sections~1--3]{Rub}, following Greither \cite[pp.~470--482]{G} for the treatment of the prime two. We give the estimates for the present units explicitly.

\subsection{The initial term and its derivatives}
Fix \(n\), abbreviate \(m=m_n\), \(K=K_n\), \(G=\Greal_n\), and take \(M=p^N\) divisible by \(p^{e+n}\). Use auxiliary primes \(\ell\nmid 2m\) split in \(K\) and equal to \(1\bmod M\). For any squarefree product \(r\) of them put \(z_r=\prod_{\ell\mid r}\zeta_\ell\) and
\[
 \xi_r=f(\zeta_m z_r) f(\zeta_m^{-1}z_r)\in\cO_{K(\mu_r)}^\times.
\]
The fields \(\Layer_n\) and \(\Q(\mu_r)\) are disjoint, and the product takes the norm for conjugation on the first factor alone. In particular \(\xi_1=f_m^2\). For \(r=s\ell\), let \(\Fr_{\ell,s}\) act on \(K(\mu_s)\) by arithmetic Frobenius, fixing \(K\). We have
\begin{equation}
       N_\ell\xi_r=\xi_s^{\Fr_{\ell,s}-1},\qquad
       \xi_r\equiv\xi_s\pmod{\mathfrak l}\quad(\mathfrak l\mid\ell), \label{eq:auxnorm}
\end{equation}
where \(N_\ell\) takes the norm down to \(K(\mu_s)\). Multiply \(f(\eta\omega)\) over the nonidentity \(\ell\)-th roots to get \(f(\eta^\ell)/f(\eta)\) by (iii). The congruence uses the common polynomial. This explains the different convention from \eqref{eq:norm}.
Let \(\sigma_\ell(\zeta_\ell)=\zeta_\ell^{g_\ell}\) with \(g_\ell\) a generator of \(\F_\ell^\times\), and let \(\sigma_\ell\) fix the other factors. Put
\[
 D_\ell=\sum_{j=1}^{\ell-2}j\sigma_\ell^j,\quad
 D_r=\prod_{\ell\mid r}D_\ell,\quad y_r=\xi_r^{D_r},\qquad D_1=1.
\]
Since \((\sigma_\ell-1)D_\ell=\ell-1-N_\ell\), we have
\begin{equation}
          y_r^{\sigma_\ell-1}
         =(\xi_r^{D_s})^{\ell-1} y_s^{1-\Fr_{\ell,s}}.               \label{eq:kderiv}
\end{equation}
As \(M\mid\ell-1\), induction gives \(y_r^{\tau-1}\in K(\mu_r)^{\times M}\) for every \(\tau\) over \(K\). This holds for the generators by \eqref{eq:kderiv}, since \(\Fr_{\ell,s}\) fixes \(K\), and then for products.

Choose \(a_\tau^M=y_r^{\tau-1}\) in that field. Its \(M\)-th roots of unity have order at most two. The \(p\)-power roots of \(\Layer_n(\mu_r)\) belong to \(\Layer_n\), and conjugation on \(\Layer_n\) alone fixes only real ones. Thus \(a_{\sigma\tau}/(a_\sigma\sigma(a_\tau))\) is a sign. The squares form a genuine cocycle, so Hilbert~90 \cite[Ch.~IV, (3.8)]{Neu} gives \(w_r^{\tau-1}=a_\tau^2\), with \(w_1=1\). Consequently
\begin{equation}
                    x_r=y_r^2/w_r^M\in K^\times,\qquad x_1=f_m^4. \label{eq:square}
\end{equation}
The extra factor in the starting term will be removed only in the rational argument.

\subsection{The valuation at a new prime}
For any prime \(\lambda\mid\ell\) in \(K\), write the vector of valuations of \(x\in K^\times\) above \(\ell\) as
\[
       v_\lambda(x)=\sum_{\sigma\in G}\ord_{\sigma\lambda}(x)[\sigma]
                     \ \in\Z[G].
\]
The coefficient of \([\sigma]\) is the valuation at \(\lambda\) of \(\sigma^{-1}x\). The same convention defines \(i_\lambda(x)\) with coefficients given by the index of the residue in \(\F_\ell^\times\) relative to \(g_\ell\), reduced modulo \(M\), whenever \(x\) is a unit above \(\ell\). These maps are equivariant. By \eqref{eq:square}, valuations of \(x_r\) away from \(r\) are multiples of \(M\), since \(y_r\) is a unit and \(K(\mu_r)/K\) is unramified there.

\begin{lemma}\label{valuation}
For \(r=s\ell\) and \(\ell\) avoiding the divisors of \(w_s,x_s\), one has
\begin{equation}
                     v_\lambda(x_{s\ell})\equiv-i_\lambda(x_s)\pmod M.       \label{eq:valvec}
\end{equation}
\end{lemma}

\begin{proof}
In forming \(r=s\ell\) we can avoid the finitely many primes in the divisors of \(w_s,x_s\). In \eqref{eq:kderiv} the term \(y_s^{1-\Fr_{\ell,s}}\) has an \(M\)-th root whose square is \(w_s^{1-\Fr_{\ell,s}}\), by the defining cocycle for \(s\). Thus the sign has already disappeared in the exact identity
\begin{equation}
 w_r^{\sigma_\ell-1}
   =(\xi_r^{D_s})^{2(\ell-1)/M}w_s^{1-\Fr_{\ell,s}}
   \equiv (y_s^2/w_s^M)^{(\ell-1)/M}
   =x_s^{(\ell-1)/M}\pmod{\mathfrak l}.                       \label{eq:rootval}
\end{equation}
Here \eqref{eq:auxnorm} applies to all the conjugates in \(D_s\), and \(\Fr_{\ell,s}\) raises residues to the \(\ell\)-th power.

Normalize the valuation above \(\lambda\) by giving \(\zeta_\ell-1\) order one. If \(j\) is the order of \(w_r\), the left side of \eqref{eq:rootval} reduces to \(g_\ell^j\), since \(\sigma_\ell\) acts trivially on residues. Downstairs
\[
 \ord_\lambda(x_r)=-Mj/(\ell-1).
\]
Writing the residue of \(x_s\) as \(g_\ell^a\), equation \eqref{eq:rootval} gives
\(j\equiv a(\ell-1)/M\bmod(\ell-1)\).
Thus \(\ord_\lambda(x_r)\equiv-a\pmod M\). Applying the argument at each conjugate prime gives the vector congruence \eqref{eq:valvec}.
\end{proof}

\subsection{Choosing the next prime}

\begin{lemma}\label{selection}
Let \(W\) be a finite \(G\)-submodule of \(K^\times/K^{\times M}\), \(a'\in \Cl_n\), and \(\psi:W\to(\Z/M)[G]\) a \(G\)-map. Infinitely many auxiliary \(\lambda\mid\ell\) can be chosen with
\begin{equation}
 [\lambda]_p=p^2a',\qquad i_\lambda(w)=u p^2\psi(w)\quad(w\in W) \label{eq:chebotarev}
\end{equation}
for a scalar unit \(u\bmod M\). Here \([\lambda]_p\) denotes the ordinary \(p\)-class and we avoid all divisors of a fixed finite set of representatives.
\end{lemma}

\begin{proof}
We spell out the two losses in the factor \(p^2\), following \cite[Corollary~3.8]{G}.
Let \(K'=K(\mu_M)\), \(K''=K'(W^{1/M})\), and \(J\) be the ordinary Hilbert \(p\)-class field of \(K\). As \(N\ge e+n\), \(K'\) contains \(\Layer_n\) by adjoining a nonreal \(p^{e+n}\)-th root. Hence \(K'=F_{tp^N}\). Its real subfield is a tower layer totally ramified over \(K\) above \(p\). Since \(J\) is totally real and unramified at finite primes, \(J\cap K'=K\).

The kernel of \(W\to K'^\times/K'^{\times M}\) is killed by 2. A root of a class trivial over \(K'\) gives a cocycle \(z\) on \(\Gal(K'/K)\) in \(\mu_M\). In additive notation central conjugation \(c\) gives
\(2z(\sigma)=(1-\sigma)z(c)\), a coboundary. This proves the assertion by adjusting the squared root. Explicitly, for \(\rho^M\in K^\times\) take \(z(\sigma)=\sigma(\rho)/\rho\) and square \(\rho\) up to a factor in \(\mu_M\). The kernel is therefore killed by \(p\), also for odd \(p\) when it is zero.

Identify \(\Z/M\) with \(\mu_M\). Kummer duality \cite[Ch.~IV, (3.6)]{Neu} gives an element of \(\Gal(K''/K')\) representing \(p\) times the identity coefficient of \(\psi\). Conjugation acts by inversion on this group, since the radicands belong to \(K\). It acts trivially on \(\Gal(JK'/K')\), so the common quotient from \(JK'\cap K''\) has exponent dividing two. Taking a further \(p\)-th power of the Kummer element makes its restriction trivial there. The same holds for \(p^2a'\) on the class field side.

For odd \(p\) the common quotient is already trivial since it is a \(p\)-group. Pair these two restrictions and apply Chebotarev in \(JK''/\Q\), choosing a prime above \(\ell\) with the specified Frobenius. The extension is Galois since \(K/\Q\) is Galois and \(W\) is stable. This Frobenius fixes \(K'\). The residue formula for \(w^{1/M}\) gives \(w^{(\ell-1)/M}\) at \(\lambda\), so the index equals the required coefficient up to the unit comparing two primitive \(M\)-th roots. Apply this to \(\sigma^{-1}w\) for the other coefficients. This proves \eqref{eq:chebotarev}.
\end{proof}

\subsection{The divisibility argument}
\begin{proposition}\label{divisibility}
If \(\chi\ne1\) and \(\chi_t\) has conductor \(t\), then \(g\mid\alpha(b_\chi)\) in \(S\). In particular \(b_\chi\in Sc'_\chi\).
\end{proposition}
\begin{proof}
Put \(A=4Q^2\alpha(b_\chi)\in\Lambda\), where \(b=(f_{m_n})_n\) and \(Q\) is from \eqref{eq:unitmap}. If \(A=0\), then \(b_\chi=0\) over \(S\), since \(Q\ne0\) and \(\alpha\) is injective there. Assume \(A\ne0\) and factor \(A=U_*V_*\). Include in \(U_*\), with multiplicity, just the irreducible factors of \(A\) dividing some \(\omega_n\). There are finitely many. Then \(V_*\) is a unit in every \(B_n[1/p]\), and \(g\) is coprime to \(U_*\) in \(S\).

Take classes \(c_i\in \Cl_n\) mapping in \eqref{eq:slots} to \(p^a\) in slot \(i\) and zero elsewhere. Set \(c_{k+1}=0\). Use
\[
 P=p^2|\Delta|,\qquad D=p^{a+2},\qquad \Pi_i=P^iD^{i-1},\qquad h_i=2^{i-1}.
\]
A map \(W\to B_n/MB_n\) equivariant for evaluation at \(\chi\) can be lifted to a \(G\)-map into \((\Z/M)[G]\) whose composite with evaluation is \(|\Delta|\) times the given map. Choose a \(\Z_p\)-linear section \(s:O\to\Z_p[\Delta]\) of evaluation and use
\[
 z\longmapsto\sum_{d\in\Delta}[d]s(\chi(d)^{-1}z)
\]
on each coefficient of the finite \(\Gamma\)-basis.

Fix \(n\) first. Take \(M=p^N\) arbitrarily large subject to \(p^{e+n}\mid M\), \(|\Cl_n|\mid M\) and
\begin{equation}
      M(\Pi_iV_*)^{-1} B_n\subset |\Cl_n|B_n\qquad(1\le i\le k).       \label{eq:precision}
\end{equation}
These finitely many conditions are possible in the finite-dimensional algebra \(B_n[1/p]\). They precede all auxiliary choices. Only the required precision depends on the layer.
Select primes \(\lambda_i\mid\ell_i\) by \eqref{eq:chebotarev} with classes \(p^2c_i\), and put \(r_i=\prod_{j\le i}\ell_j\). Write \(v_i\) for \(v_{\lambda_i}(x_{r_i})\) evaluated at \(\chi\) modulo \(M\). To start, use \eqref{eq:thetacoord} on units modulo \(M\) and lift as above. Units modulo \(M\)-th powers embed in \(K^\times/K^{\times M}\) by valuations. Equations \eqref{eq:square}, \eqref{eq:valvec}, \eqref{eq:chebotarev} give
\begin{equation}
                       v_1=u_1 P A\pmod M                     \label{eq:startval}
\end{equation}
with \(u_1\) a scalar unit. We absorb the sign in \eqref{eq:valvec} into these units. The dependence of \(u_1\) and of the primes on \(M\) will disappear on passing to ideals.
Assume the first \(i\) primes have been selected, \(1\le i\le k\), and
\begin{equation}
  \left(\prod_{j<i}g_j\right)v_i=u_i'\Pi_i U_*^{h_i}V_*\pmod M          \label{eq:induction}
\end{equation}
in \(B_n\), with a scalar unit \(u_i'\). This holds for \(i=1\) by \eqref{eq:startval}. Choose \(\beta=x_{r_i}\in K^\times\). Its divisor has the form
\[
      \Div(\beta)=\sum_{j\le i}V_j\lambda_j+M\kb ,
\]
where \(V_j\in\Z[G]\) and \(\kb\) is away from the selected primes. Let \(\widetilde v_i=(V_i)_\chi\in B_n\), so that \(\widetilde v_i\bmod M=v_i\). Apply slot \(i\) of \eqref{eq:slots} to the principal divisor. Earlier primes have zero slot there and \(M\) kills \(\Cl_n\). Thus \(D\widetilde v_i\in g_i B_n\). Define \(z=D\widetilde v_i/g_i\) uniquely in \(B_n\).

On the \((\Z/M)[G]\)-submodule generated by the class of \(\beta\), consider the map
\begin{equation}
       \rho[\beta]\longmapsto U_*^{h_i}\rho_\chi z \pmod M .       \label{eq:wellposed}
\end{equation}
Take an integral lift \(\rho\in\Z[G]\) of a relation, so \(\beta^\rho=y^M\) for \(y\in K^\times\). Then \(\rho_\chi v_i=0\bmod M\). By \eqref{eq:induction} and \eqref{eq:precision}, \(U_*^{h_i}\rho_\chi\in|\Cl_n|B_n\). Away from the selected primes the divisor of \(y\) is \(\rho\kb\). Its last valuation vector \(V'_i\) satisfies \(M V'_i=\rho V_i\). Apply slot \(i\) to \(\Div(y)\) and multiply the resulting equation by \(U_*^{h_i}\). The term from \(\kb\) dies, and the earlier slots vanish as before. We get
\[
 D U_*^{h_i}(V'_i)_\chi\in g_iB_n,\qquad
 g_i U_*^{h_i}\rho_\chi z=M D U_*^{h_i}(V'_i)_\chi\in M g_i B_n.
\]
Injectivity of multiplication by \(g_i\) on \(B_n\) gives \(U_*^{h_i}\rho_\chi z\in M B_n\). Thus \eqref{eq:wellposed} is well defined.
Lift \eqref{eq:wellposed} and select the next prime. By \eqref{eq:valvec}--\eqref{eq:chebotarev},
\(g_i v_{i+1}=u_{i+1}PD U_*^{h_i}v_i\bmod M\). This proves \eqref{eq:induction} at \(i+1\). Hence \(\Pi_{k+1}U_*^{2^k}V_*\in(g,\omega_n,M)\) for every sufficiently large \(M\) at fixed \(n\), also for \(k=0\) by \eqref{eq:startval}. First let \(N\to\infty\), then \(n\to\infty\). The principal ideal \((g)\) and the ideals \((g,\omega_n)\) are closed as continuous images of compact modules. Moreover \(\omega_n\to0\) in the maximal ideal topology, by the binomial expansion or by \(\omega_{n+1}=(1+\omega_n)^p-1\). In \(S\) we may remove \(\Pi_{k+1}\) and all factors from \(U_*\), hence \(g\mid A\).
As \(4\) and \(p\) are units of \(S\), and \(g\) is coprime to \(T\) by Lemma~\ref{classes}, this implies \(g\mid\alpha(b_\chi)\) in \(S\). Proposition~\ref{line} identifies \(gS\) with \(\alpha(c'_\chi)S\). The coordinate \(\alpha\) of Lemma~\ref{rankone} now gives \(b_\chi\in Sc'_\chi\).
\end{proof}

\subsection{Change of conductor}\label{change}
In the tower of \(p\)-units of the full fields modulo roots, the image of \(c'_\chi\) for \(t>1\) is twice a fixed Galois translate of \((d_t)_\chi\). For \(t=1\) it is \(2P_a(T)(d_1)_\chi\), since the ratio defining \(y_n\) acts by \([a]-1\). Consequently Proposition~\ref{divisibility} gives
\[
                (u_t)_\chi\in S(d_t)_\chi
\]
for each nontrivial \(\chi\) at minimal tame conductor. This assertion takes place in the localization of the inverse limit, so its denominator is uniform along the tower.

\subsubsection*{The trivial component at prime power conductor}
It remains to treat the trivial \(\Delta_1\)-component at \(t=1\). For odd \(p\) let \(B\) be the fixed field of \(U\) in \(F_{p^h}\), \(B_0=\Q\), and \(\pi=\Nm_{F_{p^h}/B}\delta_{p^h}\). At \(p=2\) take \(B=F_{2^h}\), \(B_0=\Q(i)\) and \(\pi=\delta_{2^h}\). In both cases \(P=\Gal(B/B_0)\) is a cyclic \(p\)-group, and the extension only ramifies at \(p\).

Let \(Y_B\) denote the \(p\)-adified \(p\)-units, initially retaining torsion. Norm on \((Y_B)_P\) injects into \(Y_{B_0}\). A norm-one \(p\)-unit is \(y^{\sigma-1}\) by Hilbert~90 \cite[Ch.~IV, (3.5)]{Neu}. Its representing element \(y\) has invariant divisor away from \(p\), therefore extended from the base by unramifiedness. Since \(B_0\) has class number one, a base factor makes \(y\) a \(p\)-unit. Tensoring preserves this argument.

For odd \(p\), \(\Nm\pi=p\) generates the base group after \(p\)-adification. For \(p=2\), the norms of \(\pi,\zeta_{2^h}\) are \(1-i\) and a primitive fourth root. They generate the \(2\)-adified \(2\)-units of \(\Q(i)\). By Nakayama over \(\Z_p[P]\) the indicated lifts generate \(Y_B\). Modulo roots this leaves \([\pi]\). For odd \(p\) the trivial projection is the \(U\)-average, allowed since \(|U|=p-1\). The corresponding average of \(d_{1,n}\) is then the extension of \([\pi]/|U|\). In both cases, a coefficient at the highest prescribed layer gives solutions at all lower layers by norm coherence. The nested closed sets of coefficient lifts in \(\Lambda_1\) have a common point by compactness.
\subsubsection*{Transport along the tame direction}
Now let \(\chi\) be any character on \(\Delta_t\), with minimal tame conductor \(s\mid t\). It factors through \(\Delta_s\). In the full fields the kernel of reduction from \(tp^{e+n}\) to \(sp^{e+n}\) is independent of \(n\), by the Chinese remainder theorem. Extension of units therefore commutes with the vertical norms. Norm followed by extension acts on the inflated \(\chi\)-component by the degree, so the horizontal norm is injective there after inverting \(p\). For \(x=u,d\) the norm formula \eqref{eq:norm} gives
\begin{equation}
        \Nm_{t/s}x_t=
              \prod_{\ell\mid t,\ \ell\nmid s}(1-\Fr_\ell^{-1})\, x_s. \label{eq:horizontal}
\end{equation}
If \((u_s)_\chi=a_\chi(d_s)_\chi\), the norm of the corresponding difference at \(t\) vanishes by \eqref{eq:horizontal}, giving the same equality at \(t\). Taking one character per \(p\)-adic orbit and using the product decomposition of \(\Lamt[1/p]\) proves
\begin{equation}
                   p^j u_t=\Theta d_t,\qquad \Theta\in \Lamt,\ j\ge0 .       \label{eq:denominator}
\end{equation}
The tower modulo roots is \(p\)-torsion-free. At \(t=1\) the class of \(\delta_{p^h}\) has valuation one while that of \(f_{p^h}\) has valuation zero, so \(\aug \Theta=0\). The integer \(j\) in \eqref{eq:denominator} may depend on \(p\) and \(t\).

\section{Integral saturation and compatibility}\label{saturation}

\begin{remark}
The rational comparison determines a line over a ring in which \(p\) is invertible. To recover its integral lattice, we work in the full group ring before decomposing into characters. Logarithmic differentiation in characteristic \(p\) detects divisibility up the tower. This separates the argument from any comparison of \(\mu\)-invariants and keeps \(1+c\) integral at two.
\end{remark}

\begin{lemma}[Saturation]\label{sat}
Let \(\Theta\in \Lamt\), let \(\Theta(n)\) be its projection to \(\Z_p[\Greal_n]\) and set \(d_{t,n}=[\delta_{m_n}]\). Assume \(\aug \Theta=0\) if \(t=1\). If at every layer \(\Theta(n)d_{t,n}\) is \(p\) times a completed ordinary unit class modulo roots, then \(\Theta\in p\Lamt\).
\end{lemma}

\begin{proof}
Put \(k=\kbar\), \(X_0=1+u\), \(\partial=X_0\,d/du\). At each level decompose \(\zeta_{tp^h}\) as a product of primitive roots of orders \(t\) and \(p^h\). For any primitive \(t\)-th root \(z\in k\), send those factors to \(z\) and \(X_0\) in
\[
                   k[u]/(u^{\varphi(p^h)}).
\]
The two cyclotomic integer rings tensor to the full one by surjectivity and equal ranks. In characteristic \(p\) the wild cyclotomic polynomial becomes \(u^{\varphi(p^h)}\). For \(h\ge2\) the derivation descends, as \(p\mid\varphi(p^h)\). The logarithmic derivative \(\partial y/y\) kills \(p\)-th powers and sends roots of unity to constants. Thus it is defined modulo constants on units modulo roots, and extends additively to their \(p\)-adification.

For a tame exponent \(b\in(\Z/t\Z)^\times\) and \(p\)-adic exponent \(w\in\Z_p^\times\) put
\begin{equation}
     F_{b,w,z}=-\bar w\,\frac{z^b X_0^w}{1-z^b X_0^w}
                     \quad\bmod k\quad\text{in }u^{-1}k[[u]]/k . \label{eq:logder}
\end{equation}
Here \(\bar w\) is the reduction modulo \(p\), and \(X_0^w\) is the continuous binomial power. Replacing \((b,w)\) by \((-b,-w)\) changes the expression by a constant. For \(t>1\) this is the logarithmic derivative of the conjugate of \(\delta_{m_n}\) at every retained precision.
At \(t=1\), valuation splits the group of \(p\)-units modulo roots as the sum of the ordinary unit classes and the group generated by \(d_{1,n}\). The augmentation hypothesis puts \(\Theta(n)d_{1,n}\) in the first summand. We therefore differentiate only the unit ratios
\[
              \frac{1-X_0^a}{1-X_0}=1+X_0+\cdots+X_0^{a-1}
\]
for positive lifts \(a\) of the exponents. Their logarithmic derivatives are \(F_{1,a,1}-F_{1,1,1}\). The poles cancel in each difference and the common subtractions cancel by augmentation. All denominators in the truncated ring are now units.
If \(w\equiv w'\bmod p^h\), then \(X_0^w\equiv X_0^{w'}\bmod u^{p^h}\). Subtracting the fractions in \eqref{eq:logder} loses at most two orders. For \(h\ge2\) we have \(p^h-2\ge\varphi(p^h)\), including \(p=2,h=2\). At precision \(D_h=\varphi(p^h)\) the target is \(u^{-1}k[[u]]/(k+u^{D_h}k[[u]])\). The expression factors through \(k[\Greal_n]\), where \(\omega_n=T^{p^n}\) in characteristic \(p\). Thus every fixed precision is detected in sufficiently high layers. Formula \eqref{eq:logder} extends continuously and \(k\)-linearly to
\[
    L_z:\mathfrak R=k[\Delta][[T]]\longrightarrow u^{-1}k[[u]]/k .
\]
At \(t=1\) this extension permits a formal simple pole. For the arithmetic application we use the closed subspace
\[
   \mathfrak I_t =
   \begin{cases}
     \displaystyle\bigcap_z\ker L_z,&t>1,\\[2pt]
     \ker(\aug:\mathfrak R\to k)\cap\ker L_1,&t=1 .
   \end{cases}
\]
The hypothesis gives \(\bar \Theta\in\mathfrak I_t\).
To check that \(\mathfrak I_t\) is an ideal, let \(\sigma_s\) denote substitution of \(X_0^s-1\) for \(u\). Its linear coefficient \(\bar s\) is nonzero, so substitution preserves simple poles and constants. For \(C\in\mathfrak R\), formula \eqref{eq:logder} gives
\[
             L_z([(a,s)]C)=\bar s\,\sigma_s L_{z^a}(C).
\]
The intersection over the primitive roots is stable under every group element, hence under the completed group ring by continuity. At \(t=1\) we also intersect with the augmentation ideal.
Suppose the ideal is nonzero. Write \(\Delta=P_0\times H_0'\) with \(P_0\) the \(p\)-part. Project to a nonzero character component for \(H_0'\). The augmentation ideal of \(k[P_0]\) is nilpotent, since it is generated by finitely many commuting nilpotents. Taking a last nonzero product with its powers gives a nonzero invariant under \(P_0\), with equal coefficients there. Hence \(\mathfrak I_t\) contains
\begin{equation}
      \beta(T)\sum_{a\in\Delta}\chi_0(a)^{-1}[a],
         \qquad 0\ne\beta(T)\in k[[T]],\quad \chi_0:\Delta\to k^\times. \label{eq:charsum}
\end{equation}
Write \(\beta=T^r v_*\) with \(v_*\in k[[T]]^\times\). For \(p^j\ge r\), multiplication by \(T^{p^j-r}v_*^{-1}\) replaces \(\beta\) by \(T^{p^j}=[\gamma]^{p^j}-1\) in \eqref{eq:charsum}. This multiplier preserves the ideal, and \(T^{p^j}\) itself has augmentation zero. Only the product with the finite character sum is asserted to lie in \(\mathfrak I_t\).
Choose representatives \(w\) for \(U/\{\pm1\}\) with \(U\) as in Section~\ref{towers}. At fixed \(z\) the finite sum in \eqref{eq:charsum} maps, before the factor, to the class of
\[
          F=\sum_{w,b} c_{w,b}\frac{z^bX_0^w}{1-z^bX_0^w},
                 \qquad c_{w,b}\in k^\times ,
\]
where \(b\) runs through the tame units. The additive subgroup generated by the \(w\)'s is a finite-rank free abelian group. Its group ring over \(k\) injects into \(k[[u]]\) by sending the basis monomial at \(a\) to \(X_0^a\). To see this, separate any finite support modulo \(p^r\) and use the basis \(1,X_0,\ldots,X_0^{p^r-1}\) modulo \(u^{p^r}\).

In that Laurent polynomial ring, distinct summands have relatively prime denominators. For fixed \(w\) the constants \(z^b\) differ. Distinct \(w\)'s are not rationally proportional, since a rational root of unity is a sign. Change lattice basis so one exponent lies on the first axis. Its denominator factors over \(k\) in the first variable, while the other monomial uses another variable and shares no such factor. Each numerator is a unit. Thus a prime divisor of one denominator excludes a constant sum, also in \(k((u))\).
The action of \(\gamma\) on \eqref{eq:logder} is substitution \(X_0\mapsto X_0^{1+p^e}\) since the scalar is one. Equation \eqref{eq:charsum} would therefore give
\[
                  F(X_0^{(1+p^e)^{p^j}})-F(X_0)\in k .
\]
Iterating \(p\) times fixes \(F\) exactly. This is impossible for a nonconstant Laurent series.

To see this, subtract its constant term if regular, or invert it if it has a pole, to obtain a fixed series \(w_0\) of positive order \(d\). Then \(k((u))\) is finite over \(k((w_0))\). Successive leading-term cancellation with \(u^i w_0^a\), \(0\le i<d\), represents any series in the span of \(1,u,\ldots,u^{d-1}\) over the latter field. A continuous \(k\)-automorphism fixing \(w_0\) fixes this subfield and must have finite order. But all positive iterates of the indicated substitution have distinct exponents in \(\Z_p^\times\), hence are distinct by the finite-support argument above. Thus \(\mathfrak I_t=0\), so \(\bar \Theta=0\).
\end{proof}

\begin{example}[Two checks at the prime two]\label{twoexamples}
At \(p=2\) take just \(w=1\) for the sign quotient and \(\gamma=5\). For \(t>1\) the different \(z^b\)'s already separate every denominator. For \(t=1\) the single rational term has a pole. Its use is legitimate because \eqref{eq:logder} was obtained from unit ratios when applying the divisibility hypothesis. In the ideal argument the ambient target allows Laurent series.

At \(t=3\) and the bottom level \(m=12\) take the conjugate \(1-i\zeta_3\) of the standard cyclotomic generator. For the nonidentity \(\sigma\in\Delta_3\) fixing \(i\) and interchanging the two primitive cube roots,
\[
            (1-i\zeta_3)(1-i\zeta_3^2)=i .
\]
Thus \(1+[\sigma]\) survives modulo two and kills the class modulo roots at this level. The full norm at the next level projects to twice the previous one. The same two-term tame sum at level 24, evaluated on \(1-\zeta_8\zeta_3\), gives \(1+X_0+X_0^2\) after reduction. Its logarithmic derivative is
\[
            \frac{X_0}{1+X_0+X_0^2}=1+u^2+u^3\bmod u^4 ,
\]
which survives modulo constants. These finite kernels cannot be substituted for the joint kernel in Lemma~\ref{sat}.
\end{example}

\begin{proof}[Proof of Theorem~\ref{local}]
When \(j>0\) in \eqref{eq:denominator}, Lemma~\ref{sat} applies to \(\Theta\). The right hand side is \(p\) times an ordinary unit class at every level, and the valuation condition holds for \(t=1\). Divide \(\Theta\) by \(p\) in \(\Lamt\) and cancel \(p\) in the torsion-free tower modulo roots. When \(t=1\), the augmentation remains zero at each division by torsion-freeness of \(\Z_p\). Repeating \(j\) times gives
\begin{equation}
                         u_t=a_t d_t,\qquad a_t\in \Lamt .           \label{eq:integralexponent}
\end{equation}
The same argument with zero on the left shows that \(a\mapsto a d_t\) is injective. For \(t=1\) any relation automatically has augmentation zero. The coefficient of a relation lies in \(\bigcap_j p^j \Lamt=0\).

Choose a lift of the finite projection of \(a_t\) to the full group ring. At each layer, \eqref{eq:integralexponent} says that the difference of the two lifted sides in \(\Z_p\otimes E'_{m_n}\) is in the image of the roots of unity. This follows by exactness after tensoring. When \(t>1\) both sides are ordinary unit classes, and their inclusion in the \(p\)-unit classes modulo roots is injective. Applying \(1+c\) kills the entire root term. The left side becomes \(2 f_{m_n}\), and the right side is the action of the projected coefficient on \(\eps_{m_n}\), independently of the lift. Take \(b_{p,m_n}\) to be the projection of \(a_t\) to \(\Z_p[G_{m_n}^+]\). This gives \eqref{eq:localexponent}.
For \(p=2\) and \(m=2t\), \(t\) odd, project \(b_{2,4t}\) to define \(b_{2,2t}\) and take the norm of the equation at \(4t\) to \(F_{2t}\). Equation \eqref{eq:norm} applies with \(2\mid 2t\), so no Euler factor appears. This includes \(m=2\), where \(f_2=1\) also follows by reducing in \(\Z[q]/(q^2-1)\) and using the normalization.
For \(t\) replaced by \(t\ell\), \(\ell\ne p\), let \(a'\) be the projection of \(a_{t\ell}\) to \(\Lamt\). By \eqref{eq:norm} and \eqref{eq:integralexponent},
\[
 \begin{cases}
 (a'-a_t)d_t=0 &\ell\mid t,\\
 (1-\Fr_\ell^{-1})(a'-a_t)d_t=0 &\ell\nmid t .
 \end{cases}
\]
Use injectivity of the span and then regularity of the Euler factor on \(\Lamt\). For the latter, pass to \(\Lamt[1/p]\). In each character component the factor is \(1-\lambda(1+T)^z\), with \(z\in\Z_p\setminus\{0\}\) since the integer \(\ell>1\) has infinite order in \(\Z_p^\times\). Its linear term is nonzero. The integral ring injects into this product. This proves compatibility, including the bottom level by projection.
\end{proof}

\section{Power and sign substitutions}\label{jets}
\subsection{Separation and ranks}

\begin{proposition}\label{indep}
The homomorphism \(\bigoplus_{j\ge1}\D\to V\), \((d_j)\mapsto\prod_j\psi_j d_j\), is injective. For \(S\) finite and \(m\notin S\), \(\psi_m\D\) meets the closure of \(\langle\psi_s\D:s\in S\rangle\) only in \(1\). The quotient of \(V\) by this closure has rank \(2^{\aleph_0}\).
\end{proposition}

\begin{proof}[Proof of the separation assertions]
For \(d\ne1\) choose \(k\) with \(\rho_k(d)\ne1\). Take \(M\) divisible by \(mk\) and by each index in \(S\). The image of \(\psi_m d\) in \(S_M\) is nontrivial because \(\rho_{M/m}(d)\) maps to \(\rho_k(d)\). The underlying subgroup of its factor has order \(M/m\), distinct from all \(M/s\). Directness and discreteness give both claims about independence.
\end{proof}

For a root of unity \(\eta\) and \(k\ge1\) write
\[
 \ell_{\eta,k}(f)=[z^{2k}]\log\!\left(\frac{f(\eta e^z)}{f(\eta)}\right),\qquad
 A_{r,k}(f)=r^{-2k}\sum_{\eta^r=1}\ell_{\eta,k}(f).
\]
Each functional is additive on the multiplicative group. The sum depends only on level \(r(2k+1)\), since a root of order \(d\) has multiplicity \(\lfloor n/d\rfloor\) at level \(n\). The target can be taken discrete.
Apply \eqref{blockdist} to a finite product representing \(d\in\D\) at the indicated level. All factors are units in the relevant truncated series rings, including for negative exponents. Thus \(A_{r,k}(d)=\ell_{1,k}(d)\). For \(g=\gcd(r,m)\), the map \(\eta\mapsto\eta^m\) has multiplicity \(g\) on the roots of order dividing \(r/g\), and hence
\begin{equation}
       A_{r,k}(\psi_m d)=m^{2k}g^{\,1-2k}\ell_{1,k}(d).
       \label{jetpsi}
\end{equation}

\begin{remark}[Separation by derivatives]
For another way to separate the indices, suppose that \(\psi_m d\) lies in the intersection of Proposition~\ref{indep}.
Take the finite divisor closure \(I\) of \(S\cup\{m\}\), ordered increasingly. At a fixed \(k\), let \(s=1-2k\), and put \(J_s(t)=t^s\prod_{p\mid t}(1-p^{-s})\). By summing first over prime powers and then using multiplicativity, \(\sum_{t\mid h}J_s(t)=h^s\). Thus
\[
  (\gcd(r,j)^s)_{r,j\in I}
    = U\,\operatorname{diag}(J_s(t))_{t\in I}\, U^{\mathsf T},
    \qquad U_{rt}=\mathbf{1}_{t\mid r}.
\]
The matrix on the right is invertible over \(\Q\), since \(U\) is unit lower triangular and \(s<0\). By \eqref{jetpsi} the row for \(m\) of the inverse, applied to the vector of the \(A_{r,k}\), kills every \(\psi_j\D\) with \(j\in I\setminus\{m\}\). It kills their generated closure as well. On \(\psi_m d\) its value is \(m^{2k}\ell_{1,k}(d)\).
If the element lies in the intersection, every such coefficient is zero. Inversion symmetry makes the logarithm at \(1\) even. The Taylor map at \(1\) is injective by \cite[Theorem~5.2]{H}, so \(d=1\).
\end{remark}

Put \(L_n=V_n/D_n^0\). The rank of an abelian group is the dimension after tensoring with \(\Q\). The derivative functionals used below take rational values on integral representatives by Galois invariance.
The first estimate follows from the argument at \cite[Section~3, (5)]{Units}. The second is \cite[Theorem~D]{Units}. We give both in the present notation.

\begin{lemma}\label{ranks}
For \(n\ge2\) one has
\[
 \rk D_n^0\ge\lfloor(n-1)/2\rfloor,\qquad
 \rk L_n\ge\lfloor(n-2)/4\rfloor .
\]
\end{lemma}

\begin{proof}
Write \(c_k=[z^{2k}]\log(\sinh(z/2)/(z/2))\). Each \(c_k\ne0\). Here \(U(x)=1-x\cot x\) satisfies \(xU'=x^2-U+U^2\), so all its positive even coefficients are strictly positive by induction. Substituting \(z=2ix\) and logarithmically differentiating gives the assertion. From the definition of a block,
\[
 \ell_{1,k}(B_{a,b})=c_k(a^{2k}-1)(b^{2k}-1)
                   \qquad(2k<n).
\]
Take \(t=\lfloor(n-1)/2\rfloor\), \(b=1+n!\) and \(a_i=1+ibn!\) for \(1\le i\le t\). The blocks are admissible. The matrix \((a_i^{2k}-1)_{i,k=1}^t\) is invertible. A nonzero column relation would give a nonzero polynomial of degree at most \(t\) vanishing at all \(a_i^2\) and at \(1\). This proves the first inequality.

For \(4k+2\le n\), \(A_{2,k}-A_{1,k}\) descends to \(L_n\) by lifting and \eqref{jetpsi}. On \(\psi_2 d\) it gives \((2-2^{2k})\ell_{1,k}(d)\). Use the same blocks, lifted to \(\D\), with just the first \(\lfloor(n-2)/4\rfloor\) indices and degrees. The same argument proves the second inequality.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{indep}]
The maps between the free abelian groups of finite rank \(D_n^0\) are onto and split. Their kernels have unbounded total rank. Successive choices of splittings give \(\D\simeq\prod_{i\ge1}\Z\) topologically. This torsion-free group has cardinality and rank \(2^{\aleph_0}\), since a vector space of infinite dimension over \(\Q\) has cardinality equal to its dimension. Proposition~\ref{indep} now follows in full by the surviving copy of \(\D\) and the upper bound \(|H|\le2^{\aleph_0}\).
\end{proof}

The natural map \(L\to\varprojlim L_n\) is injective by the definition of \(\D\). To lift a compatible tuple, choose a representative at the first level. Any representative at the next level has discrepancy in \(D_n^0\). Correct it using surjectivity of \(D_{n+1}^0\to D_n^0\), and continue. Compatible representatives give an element of \(V\), since their inverses are compatible and normalization is detected at level two. This proves surjectivity. The kernel of \(L\to L_n\) equals the image of \(\ker(V\to V_n)\), by lifting the discrepancy to \(\D\). These images are a neighborhood basis for the quotient topology. Thus the identification is topological.

\subsection{The sign map at a fixed level}
For \(d\in\D\), \eqref{blockdist} with \(r=2\), applied to a representative at level \(2n\), gives
\[
                 d\,\tau d=\psi_2 d .
\]
Thus \(j(d)=\psi_2d\,\D\) is injective by Proposition~\ref{indep}. In particular \(\tau\) does not induce an endomorphism of \(L\). Compare the finite identity at twice odd order in \cite[Lemma 6.2]{Hoe}.

\begin{lemma}\label{witness}
For every \(N\ge14\) there exists an element \(d_N\in\D\) with
\begin{equation}
  \pi_{14}(d_N)\ne1,\qquad \pi_N(\tau d_N)=\pi_N(d_N).
  \label{eq:signlevel}
\end{equation}
\end{lemma}

\begin{proof}
Put \(M=(2N)!\), \(b=1+M\), and let
\[
 U=\{r\in(\Z/M\Z)^\times:r\bmod7\in\{1,2,4\}\}.
\]
For each \(r\in U\) choose \(2N\) distinct positive integers \(a_{rt}\) congruent to \(r\bmod M\) and to \(1\bmod b\), by the Chinese remainder theorem. The pairs \((a_{rt},b)\) are admissible at \(2N\). By interpolation at these nodes and clearing denominators simultaneously, there are integers \(w_{rt}\) and one integer \(C>0\) such that for every \(r\)
\begin{equation}
 \sum_t w_{rt} a_{rt}^h=C\mathbf{1}_{h=1},\qquad 0\le h<2N .
 \label{eq:moment}
\end{equation}
The functional taking the coefficient of degree one on polynomials of degree below \(2N\) is a rational linear combination of evaluations. For example, take \(a_{rt}=br-M+tMb\) for \(0\le t<2N\) and \(1\le r<M\). Then \(C=(Mb)^{2N-1}(2N-1)!\) clears the denominators of every Lagrange basis polynomial. Choose \(d_N\in\D\) lifting \(\prod_{r,t}B_{a_{rt},b}^{w_{rt}}\) at level \(2N\).

For every root \(\xi\) of order at most \(2N\), these blocks have value 1 at \(\xi\). For \(\xi\ne1\) use \(b\equiv1\bmod M\), and note that the normalizing exponent is divisible by \(M\) since \(a_{rt}\) is odd. At 1 use continuity. Define
\[
 c(x)=\frac{x+1}{2(x-1)}\quad (x\ne1),\qquad c(1)=0,\qquad
 S(x)=\sum_{r\in U}c(x^r)\quad(x^M=1).
\]
We claim for \(s=\ord\xi\le2N\) that
\begin{equation}
 \log d_N(\xi e^z)
    \equiv C(b-1)S(\xi)z\pmod{z^{\lfloor2N/s\rfloor}} .
 \label{eq:signjets}
\end{equation}
To see the coefficient calculation, set
\[
 W_x(z)=e^{-(b-1)z/2}[b](xe^z),\qquad [b](X)=1+\cdots+X^{b-1}.
\]
Then \(B_{a_{rt},b}(\xi e^z)=W_{\xi^r}(a_{rt}z)/W_\xi(z)\). The constant terms in this ratio coincide. Take the logarithm of each series divided by its own constant, which is \(b\) at \(x=1\) and \(1\) otherwise. The logarithmic derivative of \(W_x\) at zero is \((b-1)c(x)\), by the geometric sum and \(x^b=x\) for \(x^M=1\), with the case \(x=1\) following by symmetry. For every higher degree \(h<2N\) the numerator contributes a fixed coefficient times \(a_{rt}^h\), the denominator a fixed coefficient. Now \eqref{eq:moment} gives \eqref{eq:signjets} in every degree retained by \(P_{2N}\).
We show \(S(-x)=S(x)\) for \(x^M=1\). For odd order \(x\), choose a unit \(u\bmod M\) congruent to 2 on the odd part of \(M\) and to 1 on its 2-part. Then \(u\in U\) and \(S(x^2)=S(x)\) by permutation. Since \(c(y)+c(-y)=2c(y^2)\), also for \(y=\pm1\), summing gives \(S(-x)=S(x)\). This includes roots of twice odd order by replacing \(x\) by \(-x\). If the 2-part of the order of \(x\) is \(2^h\) with \(h\ge2\), take instead \(u\equiv1\) on the odd part of \(M\) and \(u\equiv1+2^{h-1}\) on its 2-part. Then \(u\in U\), \(x^u=-x\), and the same permutation proves the claim.

If \(\xi\) has order \(s\le N\), then \(-\xi\) has order at most \(2s\). Thus \eqref{eq:signjets} at both roots is available through all degrees below \(\lfloor N/s\rfloor\). The identical constant values and the sign identity give equality in \(R_N\otimes\C\), hence in \(R_N\) by freeness.
For \(\zeta=e^{2\pi i/7}\) put \(A=\zeta+\zeta^2+\zeta^4\). Then \(A+\bar A=-1\) and \(A\bar A=2\), by listing the six nonzero differences. Reduction of \(U\) modulo 7 gives each of \(1,2,4\) equally often. Since \(1/(x-1)=\tfrac17\sum_{j=0}^6 jx^j\) for \(x^7=1\ne x\), we have
\[
  \frac{6S(\zeta)}{|U|}=2\sum_{r=1,2,4}c(\zeta^r)
       =3+2(A+2\bar A)=-(1+2A),\qquad (1+2A)^2=-7 .
\]
Thus \eqref{eq:signjets} detects \(d_N\) through the first derivative at order 7, proving \eqref{eq:signlevel}. The construction also gives \(\rho_m(d_N)=1\) for \(m\le 2N\).
\end{proof}

\subsection{The index of the image}

\begin{proof}[Proof of Theorem~\ref{sign}]
Continuity follows from that of \(\tau\), and we have seen injectivity above. Since \(\tau d_N/d_N\in\ker\pi_N\), we have \(j(d_N)\to1\) in \(L\) while \(d_N\) fails to converge to \(1\) in \(\D\). This proves discontinuity of the inverse on the image.
We compute the index using \eqref{eq:signlevel} and \(L=\varprojlim L_n\).
Let \(\bar\rho_r:L\to S_r^\times/W(C_r)\) be induced by \(\rho_r\). For all \(m\ge2\) and \(d\in\D\),
\begin{equation}
 \bar\rho_{2m}(j(d))=1\quad\Longrightarrow\quad\rho_m(d)=1 .
 \label{Hdet}
\end{equation}
Under the hypothesis on the left, \(w=\rho_{2m}(\psi_2 d)\) belongs to \(W(C_{2m})\) and is fixed by \(q\mapsto -q\). Every generator of this factor satisfies \eqref{blockdist} for \(r=2\), so for \(\xi^{2m}=1\)
\[
                 w(\xi)^2=w(\xi^2).
\]
The forward orbit of \(\xi\) under squaring is finite. Since the values are nonzero, iteration gives \(|w(\xi)|=1\). By the modulus argument in Lemma~\ref{sym}, \(w=1\) in \(S_{2m}\). The embedding \(S_m\hookrightarrow S_{2m}\) on \(q\mapsto q^2\) proves \eqref{Hdet}. Joint detection also gives injectivity of \(j\) directly.
Put \(J=j(\D)\). To distinguish cosets in \(\overline J/J\), start at \(N_1=14\) and choose recursively
\[
 \pi_{14}(d_{N_i})\not\equiv1\bmod h_iR_{14},\qquad h_i\ge2,\qquad
 m_i=M(14,h_i),\quad N_{i+1}>\max(N_i,2m_i).
\]
The first choice is possible by freeness and \eqref{eq:signlevel}. For each binary sequence \(a\) form
\[
                  y_a=\prod_{i\ge1}j(d_{N_i})^{a_i}\in\overline J.
\]
The \(i\)-th factor is trivial at level \(N_i\) by \eqref{eq:signlevel}, so all coordinates stabilize.

Fix one coset of \(J\) meeting the family and take \(y_b\) in that coset. For each sequence \(a\) with \(y_a\) in this coset, write \(y_a/y_b=j(e_a)\). If \(a,a'\) in the coset first differ at \(i\), then
\[
      j\big(e_a e_{a'}^{-1}d_{N_i}^{\,a'_i-a_i}\big)
                      =1\quad\text{at level }2m_i .
\]
The earlier factors cancel and the later ones vanish at that level. The map \(\bar\rho_{2m_i}\) factors through \(L_{2m_i}\), since \(D^0_{2m_i}\) maps onto \(W(C_{2m_i})\). By \eqref{Hdet} and \eqref{depth},
\[
  \pi_{14}(e_a e_{a'}^{-1})
       \equiv\pi_{14}(d_{N_i})^{a_i-a'_i}\not\equiv1\bmod h_iR_{14}.
\]
Thus \(a\mapsto\pi_{14}(e_a)\) injects this set of sequences into the countable ring \(R_{14}\). Each coset accounts for at most countably many sequences, and \(L\) itself has cardinality at most \(2^{\aleph_0}\). This proves the index assertion and hence nonclosedness.
\end{proof}

The subgroup \(\D\,\tau\D=\D\,\psi_2\D\) is the inverse image of \(J\). It is not closed since the projection is a quotient map. Its closure is proper by Proposition~\ref{indep} with \(m=3\). For even \(m\), \(\tau\psi_m d=\psi_m d\), and for odd \(m\),
\[
             \tau\psi_m d=\psi_{2m}d/\psi_m d .
\]
Thus adjoining the sign changes does not enlarge the subgroup generated by all power substitutions. We return to its closure in Section~\ref{powersec}.

\section{The quotient and its complements}\label{split}
Use additive notation for \(L\) and its quotients. Put \(T_n=\Tor(L_n)\), \(A_n=L_n/T_n\), \(K_{\mathrm c}=\varprojlim T_n\) and \(A=\varprojlim A_n\).

\begin{proposition}\label{compact}
The subgroup \(K_{\mathrm c}\) is the largest compact subgroup of \(L\), and \(A\) is noncanonically isomorphic as a topological group to \(\prod_{j\ge1}\Z\). The arithmetic implication of Theorem~\ref{distribution} gives \(K_{\mathrm c}=0\). Under \(K_{\mathrm c}=0\), the natural map \(\beta:L\to A\) is a topological isomorphism and for each \(n\) the maps \(T_m\to T_n\) are zero for all sufficiently large \(m\).
\end{proposition}

\begin{proof}
By Section~\ref{jets}, \(L=\varprojlim L_n\) topologically. Each \(T_n\) is finite by finite generation, and \(A_n\) is free of finite rank. The transitions on \(A_n\) are onto. Each compatible element of \(A\) has at each level a nonempty finite set of lifts to \(L_n\). In the product of those finite sets, compatibility is closed and every finite subsystem is solvable by lifting at the highest indicated level and reducing. Compactness gives a compatible lift. Thus
\[
               0\longrightarrow K_{\mathrm c}\longrightarrow L
                 \xrightarrow{\beta} A\longrightarrow0
\]
is exact. As an inverse limit of finite groups, \(K_{\mathrm c}\) is compact. Every compact subgroup of \(L\) has finite image in each discrete \(L_n\), and hence is contained in \(K_{\mathrm c}\).
Suppose the class of \(v\) lies in \(K_{\mathrm c}\). For fixed \(p,n\), a positive power of \(\pi_{pn}(v)\) belongs to \(D_{pn}^0\). By Section~\ref{laws}, \(\pi_n(C_p(v))\) is therefore a torsion unit. Its value at \(1\) is \(1\). For odd \(p\) this follows by pairing complex conjugates in the norm of the unit \(v(\zeta_p)\). For \(p=2\) it follows from \(v(-1)=1\).
The image in \(\Q[q]/((q-1)^n)\) of this torsion unit belongs to the group \(1+(q-1)\), which is torsion-free by the truncated logarithm. Thus \(C_p(v)\) has constant Taylor expansion \(1\) for each \(p\). By Habiro's Taylor injectivity theorem \cite[Theorem~5.2]{H} it is \(1\) in \(H\). Thus (ii) in Theorem~\ref{distribution} holds, giving \(v\in\D\) and \(K_{\mathrm c}=0\). The torsion exponent may vary with the level.
Assume \(K_{\mathrm c}=0\). For fixed \(n\), the images of \(\Tor(L_m)\) in \(\Tor(L_n)\) are decreasing finite groups. A point in their stable image has compatible torsion lifts by compactness of the product of the finite torsion groups. Every finite set of compatibility conditions is met by reducing a lift from a sufficiently high level. The stable image is therefore the projection of \(K_{\mathrm c}\), hence zero.
Choose any \(m\ge n\) after stabilization. If \(\beta(x)\) vanishes at level \(m\), then the coordinate of \(x\) in \(L_m\) lies in \(T_m\) and its coordinate in \(L_n\) vanishes. This proves continuity of \(\beta^{-1}:A\to L\). 

Independently of the vanishing of \(K_{\mathrm c}\), the transitions between the free abelian groups of finite rank \(A_n\) are surjective and split. Their ranks are unbounded by Section~\ref{jets}. Choosing bases of the first group and the successive kernels gives the asserted countable product with discrete factors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{splitting}]
Once \(K_{\mathrm c}=0\), Proposition~\ref{compact} gives a topological isomorphism \(V/\D\simeq\prod_{j\ge1}\Z\). Let \(e_j\) be the standard coordinate vectors. The quotient map \(V\to V/\D\) is open. Since \(e_j\to0\), there are lifts \(x_j\to1\) in \(V\). For example take a lift in the deepest kernel \(\ker\pi_n\), \(2\le n\le j\), whose image contains \(e_j\), or an arbitrary lift if no such kernel exists. At each fixed depth the requirement is eventually met.

The product \(s((z_j))=\prod_j x_j^{z_j}\) stabilizes at each level, defines a normalized unit and is continuous. Finite truncations show that it is a section. Writing \(\bar v\) for the quotient coordinate, the continuous maps
\[
        v\mapsto(v\,s(\bar v)^{-1},\bar v),\qquad
        (d,z)\mapsto d\,s(z)
\]
are inverse to each other.
In fact every abstract homomorphism \(L\to V\) is continuous. Here is the relevant case of Specker's theorem \cite{S}. For \(h\colon\prod_{i\ge1}\Z\to\Z\), suppose no tail lies in the kernel. Choose \(y_j\) vanishing in the first \(j\) coordinates with \(h(y_j)>0\). Starting with \(d_1=1\), choose \(d_{j+1}\) divisible by \(d_j\) and larger than \(2S_j\), where \(S_j=\sum_{i\le j}d_i h(y_i)\). The coordinatewise finite sum \(y=\sum_j d_jy_j\) satisfies \(h(y)\equiv S_j\bmod d_{j+1}\), since the tail after \(j\) is divisible by \(d_{j+1}\) in the product. This is impossible as both \(S_j\) and \(d_{j+1}-S_j\) tend to infinity. Thus \(h\) factors through finitely many coordinates. Apply this to each coordinate of the projections to the finite-rank free groups \(V_n\), using Proposition~\ref{compact} for the domain.

In particular every algebraic complement of \(\D\) gives a continuous homomorphic section. Its image is closed, being the fixed set of the associated continuous projection of \(V\).
Let \(P\colon V\to L\) be the quotient map. Given one continuous homomorphic section \(s_0\), all the others are precisely
\[
 s_\alpha(x)=s_0(x)\alpha(x),\qquad \alpha\in\operatorname{Hom}_{\mathrm{cont}}(L,\D),
\]
since the pointwise ratio of two sections takes values in \(\ker P\). There are nontrivial \(\alpha\), obtained by composing an integer coordinate of \(L\) with \(j\mapsto d^j\) for any \(1\ne d\in\D\). The automorphism \(v\mapsto v\alpha(Pv)\) fixes \(\D\) pointwise and induces the identity on \(L\). Its inverse sends \(v\) to \(v/\alpha(Pv)\). It moves \(s_0(L)\) to the distinct complement \(s_\alpha(L)\) when \(\alpha\ne1\). Thus the pair of topological groups \((V,\D)\) alone singles out no such complement.
For \(1\ne d\in\D\), \(j(d)\ne0\) by Proposition~\ref{indep}. If a complement contained \(\tau\D\), its section \(s:L\to V\) would satisfy \(s(j(d))=\tau d\) for every \(d\). Then \(\tau\circ s\) would invert \(j\) continuously on its image, contrary to Theorem~\ref{sign}.
\end{proof}

Combining this with the elementary splitting in \cite[Section~3, (4)]{Units} gives a decomposition of all units.
The continuous homomorphism \(u\mapsto(u(1),u'(1)/u(1))\) to \(\{\pm1\}\times\Z\) has section \((\epsilon,e)\mapsto\epsilon q^e\) and kernel \(V\). Thus \(H^\times\simeq\{\pm1\}\times q^\Z\times V\) independently of the distribution criterion. Applying Theorem~\ref{splitting} to the last factor gives
\[
  H^\times\simeq \{\pm1\}\times q^\Z\times\D\times\prod_{j\ge1}\Z .
\]

\section{The closure of the power substitutions}\label{powersec}
Theorem~\ref{distribution}(iv) uses the single factor attached to the full group. The closure condition in Theorem~\ref{powers} uses the factors of all subgroups. Put \(Y_M=\rho_M(\Pow)=Y(C_M)\), where the last equality is the cyclic image calculation in Section~\ref{hoe}. For \(M\ge1\) set
\[
 U(M)=\{u\in S_M^\times:u(1)=1,\ u'(1)\equiv0\bmod M\},\qquad
 \QQ_M=U(M)/Y_M.
\]
Thus \(U(M)\) denotes the group written \(U_2\) at a fixed order in Section~\ref{hoe}. For \(M\mid N\) write \(r_{N,M}\) for reduction, on rings or on the indicated groups. All inverse limits indexed by cyclic orders use divisibility. Put \(\QQ=V/\gbar\).
The subgroup criterion \eqref{closure} gives
\begin{equation}
 \gbar=\{v\in V:\rho_M(v)\in Y_M\text{ for every }M\ge2\}.
 \label{critgamma}
\end{equation}
Here \(Y_M\) includes the factors on \emph{all} subgroups of \(C_M\). In Theorem~\ref{distribution}(iv) one uses just the factor attached to \(C_M\) itself. The distinction between these tests persists in the limit.
By Section~\ref{jets} the group \(\D\) is nontrivial. Proposition~\ref{indep} applied to the indices \(1,2\) gives \(\D\subsetneq\Pow\). Put \(X=\gbar\) and \(X_r=\overline{\langle\psi_m\D:1\le m\le r\rangle}\). If \(X_r\) had interior in \(X\), it would contain \(X\cap\ker\pi_n\) for some \(n\). The map \(\pi_n\psi_{r+1}:\D\to V_n\) has nontrivial kernel by the ranks. The image under \(\psi_{r+1}\) of a nonidentity member of that kernel contradicts Proposition~\ref{indep}. Thus every \(X_r\) has empty interior. The group \(X\) is complete metrizable, being closed in \(V=\varprojlim V_n\). The Baire category theorem excludes \(X=\Pow\), since \(\Pow\subseteq\bigcup_r X_r\).
To prove the last strict inclusion, we construct a class of order three in \(\QQ_{74}\) and realize it by a unit in \(V\). First, if \(s\ge2\) is coprime to \(M\), a class in \(\QQ_M\) killed by \(s\) extends to a compatible family of classes killed by \(s\). Next, \eqref{torq} realizes every such family in the Habiro quotient. This second step requires only a common annihilator \(s\ge2\).

The comparison concerns classes. A unit representative can be prescribed at one chosen cyclic order. The proof uses Lemma~\ref{lift} and the forward product identity \eqref{blockdist}.

\subsection{Transfer between cyclic orders}

\begin{lemma}\label{transfer}
Fix a prime \(p\) and write \(M=p^am\) with \(p\nmid m\). Let \(r=p^a\). There is a homomorphism
\begin{equation}
 E_p:U(M)\longrightarrow U(Mp),\qquad
 r_{Mp,M}E_p(u)=u^r,\qquad E_p(Y_M)\subseteq Y_{Mp}.
 \label{epmap}
\end{equation}
\end{lemma}

\begin{proof}
Choose \(e>0\) congruent to \(1\) modulo \(m\) and to \(0\) modulo \(p^{a+1}\). At orders \(M,Mp\) we have compatible sections \(\sigma\) from \(S_m\) sending its generator to \(q^e\). They preserve normalization since \(Mp\mid me\), and preserve the groups \(Y\) by power substitution. For \(u\in U(M)\) put \(u_m=r_{M,m}u\) and \(t=u/\sigma u_m\). Represent \(t\) by \(T=1+(q^m-1)w\). Frobenius in characteristic \(p\) gives
\[
 k=\frac{T^r-1-(q^M-1)w^r}{p}\in\Z[q],\qquad v=1+k[p]_{q^M}.
\]
On roots of \(q^M=1\) the value of \(v\) is \(t^r\). On the remaining \(Mp\)-th roots it is \(1\). These values determine \(v\) uniquely in \(S_{Mp}\). Applying the construction to \(t^{-1}\) gives its inverse. Since \(k(1)=0\), we have
\[
 v'(1)=pk'(1)=M\big(w(1)-w(1)^r\big)\equiv0\bmod Mp.
\]
Set \(E_p(u)=v(\sigma u_m)^r\). The root values prove multiplicativity and independence of the representative.
For \(y=\rho_M\psi_j d\) with \(d\in\D\), choose \(j'>0\) in the same class modulo \(M\) with \(b=v_p(j')\le a\). If \(p^{a+1}\mid j\), take \(j'=j+M\). Otherwise take \(j'=j\). Put \(h=M/p^b\). The element
\[
 \rho_{Mp}\left(
   \frac{\prod_{i=0}^{p-1}\psi_{j'(1+ih)}d}{\psi_{pj'}d}
 \right)\in Y_{Mp}
\]
equals \(y^p/\psi_p y\) on the old roots and \(1\) on the new ones. Here \(\xi^{j'h}\) is \(1\) on the former and primitive of order \(p\) on the latter, where \eqref{blockdist} applies. Products give this construction for every \(y\in Y_M\).

If \(u\in Y_M\) then \(t\in Y_M\). Apply the construction to \(y=\psi_{p^i}t\) for \(0\le i<a\) with exponents \(p^{a-1-i}\). On old roots the product telescopes to \(t^r/\psi_r t=t^r\), since \(t\) is \(1\) on \(\mu_m\). On new roots it is \(1\). Thus \(v\in Y_{Mp}\), including the empty product for \(a=0\). This proves \eqref{epmap}.
\end{proof}

\subsection{Prescribing a cyclic class}\label{prescribe}
Suppose \(x\in\QQ_M\) is killed by \(s\ge2\) with \((s,M)=1\). Along the chain \(M,M^2,\ldots\), insert one prime at a time. At each step \(D\to Dp\) lift the current class \(y\) by \(E_p(y^c)\), with \(c p^{v_p(D)}\equiv1\bmod s\). Equation \eqref{epmap} makes this well defined on classes, killed by \(s\), and a lift of \(y\). Reduction gives a compatible family over all orders supported on primes dividing \(M\).

For any other order \(N=D b\), take \(D\) to be its full part supported on \(M\). Use \(q\mapsto q^e\) from \(S_D\) to \(S_N\), with \(e\equiv1\bmod D\), \(e\equiv0\bmod b\). It preserves normalization and power substitutions. These sections commute with reduction by uniqueness of the Chinese remainder classes. We obtain a member of \((\varprojlim_N\QQ_N)[s]\) whose coordinate at \(M\) is \(x\).

\subsection{Comparison at fixed exponent}
For a multiplicative abelian group \(G\) write \(G[s]=\ker(g\mapsto g^s)\), \(G/s=G/G^s\), and \(\widehat G=\varprojlim_s G/s\).

\begin{proposition}\label{torsioncomp}
Reduction induces an isomorphism
\begin{equation}
        \QQ[s]\simeq(\varprojlim_M\QQ_M)[s]\qquad(s\ge2).
        \label{torq}
\end{equation}
\end{proposition}

\begin{proof}
Let \(\Pow_*=\{\pm q^j:j\in\Z\}\Pow\), \(\gr_n=R_n^\times/\pi_n\Pow_*\) and \(\gs_M=S_M^\times/\rho_M\Pow_*\). Both types of quotient are finitely generated by Section~\ref{cyclic} and the unit theorem. The elementary splitting \(H^\times\simeq\{\pm1\}\times q^\Z\times V\) of Section~\ref{split} identifies \(\QQ\) with \(H^\times/\overline{\Pow_*}\) and \(\QQ_M\) with \(\gs_M\). Here the derivative at cyclic order \(M\) is taken modulo \(M\). Moreover \(H^\times/\overline{\Pow_*}\simeq\varprojlim_n\gr_n\). The kernel before passage to the quotient is the closure. For surjectivity correct successive representatives through the surjections \(\pi_{n+1}\Pow_*\to\pi_n\Pow_*\).

For fixed \(s\), reduction gives maps \(\gr_n/s\to\gs_M/s\) for \(n\ge M\). In the reverse direction fix \(n,s\), put \(d=(n-1)!\), \(b=sd\) and take \(M\) divisible by \(n!bd\). In \(R_n\) we have \(q^{n!}-1\in J_n\), \(J_n^n=0\). Expanding the power gives \(q^M-1\in bJ_n\) since \(b\mid\binom{M/n!}{i}\) for \(1\le i<n\). Also \(1+bJ_n\subseteq(R_n^\times)^s\) by the truncated binomial series of exponent \(1/s\), whose degree \(i<n\) coefficient after scaling is integral since \(i!\mid d^i\).

Thus a representative of a cyclic unit is a unit at level \(n\), by lifting its inverse up to a nilpotent. Its class modulo powers is well defined, since changing representatives multiplies it by an element of \(1+bJ_n\). A common higher representative respects the images of \(\Pow_*\). The resulting maps \(\gs_M/s\to\gr_n/s\) are compatible by comparing at common multiples. The two composites, at sufficiently large indices, are ordinary transitions, using the same representative. The construction respects divisibility in \(s\). Hence
\[
    \varprojlim_M\widehat{\gs}_M\simeq
    \varprojlim_s\varprojlim_M(\gs_M/s)\simeq
    \varprojlim_s\varprojlim_n(\gr_n/s)\simeq\varprojlim_n\widehat{\gr}_n .
\]
For finitely generated abelian \(G\), the map \(G\to\widehat G\) is injective and \(G[s]=\widehat G[s]\), since \(\widehat\Z\) is torsion-free. Take kernels of multiplication by \(s\) on both sides to get \eqref{torq}, induced by the natural reductions.
\end{proof}

\subsection{An obstruction at cyclic order 74}

\begin{proof}[Completion of the proof of Theorem~\ref{powers}]
Put \(X^{37}=1\) and \(\sigma y(X)=y(X^2)\). The maps \(q\mapsto X,-X\) identify
\[
 S_{74}= S_{37}\times_{S_{37}/2}S_{37}.
\]
Here \(q^{37}-1\) and \(q^{37}+1\) generate the ideal \((2,q^{37}-1)\) together and their principal ideals intersect in the product by monic division. Put \(W=\rho_{37}\D\). It is stable under every automorphism by Section~\ref{hoe}. Explicitly, for odd \(a,b,h\) prime to \(37\), the identity \(B_{a,b}(q^h)=B_{ha,b}/B_{h,b}\) holds at this order, choosing coprime lifts of the parameters. Thus \(W=Y_{37}\), since powers act through automorphisms or augmentation. We have
\begin{equation}
 Y_{74}=\{(a,b)\in W^2:b/a\in(\sigma-2)W\},\qquad
 (\sigma-2)y=(\sigma y)y^{-2}.
 \label{y74}
\end{equation}
Even powers give the full diagonal since \(\sigma\) acts bijectively. For any odd power the second value is \(\sigma a/a\), by \(d(x)d(-x)=d(x^2)\) for \(d\in\D\). All \(a\in W\) occur by using the first power. This proves both inclusions.
Take \(w=B_{39,113}\) at cyclic order \(37\). Section~\ref{hoe} gives \(w\in W\). Set \(h=(2^{18}-1)/3=87381\). For \(x^{37}=1,\ x\ne1\),
\[
 w(x)=x^{-19}(1+x^2)/(1+x).
\]
Modulo \(2\) at nonidentity roots this is \(x^{18}+x^{-18}\). Since \(h=\sum_{i=0}^8 4^i\), repeated squaring gives \(w^h=1\bmod2\). Explicitly the product of \(X^a+X^{-a}\) for \(a=18,2,8,5,17,6,13,15,14\) in \(S_{37}/2\) is \(\sum_{j=1}^{36}X^j\), equal to \(1\) at nonidentity roots. Augmentation gives \(1\) separately and \(X^{37}-1\) is square-free modulo \(2\).

Thus \(u=(1,w^h)\) is a unit. Its derivative is zero modulo \(37\) from the first component and even because \(u(1)=u(-1)=1\). Hence \(u\in U(74)\). Since \(\sigma^{18}=1\) on \(W\) by symmetry and \(2^{18}\equiv-1\bmod37\), the identity
\[
 (2-\sigma)\sum_{i=0}^{17}2^{17-i}\sigma^i=2^{18}-\sigma^{18}
\]
implies \(u^3\in Y_{74}\) by \eqref{y74}.
Take \(z=1309\) of order \(37\) in \(\F_{1999}^\times\). For \(y\in W\) set
\[
 \lambda(y)=\prod_{i=0}^{17} y(z^{2^i})^{\,2^{-i}\bmod 27}
 \quad\text{in }\F_{1999}^\times/(\F_{1999}^\times)^{27}.
\]
Since \(y\) is a unit, each evaluation is nonzero. Cyclic permutation of the evaluations gives \(\lambda(\sigma y)=\lambda(y)^2\) by symmetry and \(2^{18}\equiv1\bmod27\). Thus \(\lambda\) kills \((\sigma-2)W\). The 18 evaluations of \(w\), in order, are
\[
\begin{gathered}
1485,359,556,1340,1311,1315,301,1880,256,\\
412,227,194,743,1614,1834,1635,1351,1159 .
\end{gathered}
\]
With least positive exponents their weighted product is \(68\) modulo \(1999\). As \(1998=27\cdot74\), the map \(x\mapsto x^{74}\) identifies the quotient by \(27\)-th powers with the group of \(27\)-th roots of unity. Since
\[
                 68^{666}=1190\ne1 \pmod{1999},
\]
the class of \(68\) has order \(27\). As \(h\equiv9\bmod27\), \(\lambda(w^h)\) has order three. This excludes \(u\in Y_{74}\) by \eqref{y74}. Thus \(uY_{74}\) has order exactly three.
Since \(3\nmid74\), the construction in Section~\ref{prescribe} gives an element of \((\varprojlim_M\QQ_M)[3]\) with this prescribed coordinate. Equation~\eqref{torq} lifts its class to \(\QQ[3]\). Take a representative in \(V\) and correct its reduction by an element of \(\Pow\), possible since \(\rho_{74}\Pow=Y_{74}\). The resulting \(v_0\) satisfies
\[
   \rho_{74}v_0=u,\qquad v_0^3\in\gbar,\qquad v_0\notin\gbar .
\]
This proves the last strict inclusion in Theorem~\ref{powers}.
\end{proof}

The class constructed here has order three in \(V/\gbar\simeq L/(\gbar/\D)\). This gives an obstruction to density and leaves the structure of the full quotient open. Theorem~\ref{splitting} gives the separate assertion that \(L\) itself is torsion-free.
\appendix
\section{Torsion at levels five and six}\label{A}
Recall \(V_n=\pi_n V\) and \(T_n=\Tor(V_n/D_n^0)\). Denote by \(m(n)\) the least \(m\ge n\) for which \(T_m\to T_n\) is zero, when such an \(m\) exists.

\begin{proposition}\label{transition}
One has \(V_5/D_5^0=T_5\simeq\Z/2\Z\), generated by the class of \(d(q^2)\), where \(d\) is any lift in \(\D\) of \(B_{13,11}\) at level five. The least vanishing level is \(m(5)=6\).
\end{proposition}

\begin{proof}
We use Lemma~\ref{sym} and Lemma~\ref{lift}. Work with \(v\in V\). We have \(v(q)=v(q^{-1})\), \(v(-1)=1\) and \(v^{\prime}(-1)=0\).
\subsubsection*{Integral coordinates}
Let \(X=q+q^{-1}-2\). A representative at level eight has the form \(w(X)+q h(X)\), with \(w,h\in\Z[X]\), since \(q^2=(X+2)q-1\). Symmetry forces \((q-q^{-1})h(X)=0\) in \(R_8\). The discarded term \(qh(X)\) vanishes to orders at least \(7,3\) at \(1,-1\), respectively, and vanishes at every other root of order at most eight. Hence \(w\) suffices for all values and jets used below. In particular \(w(0)=w(-4)=1\). Its values at \(-3,-2\), corresponding to orders three and four, are rational units. Since \(X(X+4)\mid w-1\), both are \(1\).

Write \(\zeta=e^{2\pi i/5}\), \(\phi=1+\zeta+\zeta^{-1}=(1+\sqrt5)/2\). The real units of \(\Z[\zeta]\) are \(\pm\phi^j\). A positive unit in \([1,\phi)\) of norm \(+1\) has trace in \([2,\sqrt5)\) and must be 1. For norm \(-1\) its trace lies in \([0,1)\), forcing the real value 1, impossible for that norm. Scaling proves the assertion. As \(\phi\equiv3\bmod (1-\zeta)\), the real units reducing to 1 are generated by \(-\phi^{-2}=B_{13,7}(\zeta)\), the equality following by substitution. Dividing by a power of a lift in \(\D\) of this block at level five makes \(v(\zeta)=1\). We continue to write \(v\) for this adjusted global unit and take its representative \(w\) at level eight.

Consequently
\[
 w(X)=1+X(X+2)(X+4)F(X),\qquad F(X)=(X+3)(X^2+5X+5)H_0(X)
\]
with integral polynomials. Write \(s=H_0(0),\,t=H_0'(0)\) and
\(\log v(e^z)=A z^2+B z^4+O(z^6)\). Since \(X(e^z)=z^2+z^4/12+O(z^6)\),
\begin{align}
 A&=120s,\qquad B=260s+120t-7200s^2,\label{jetfive}\\
 F(0)&=15s,\qquad 8F'(0)=B-100s+7200s^2.\label{F}
\end{align}
The pair \((A,B)\) is additive and detects the adjusted unit at level five. All values are fixed there, the first derivative at \(-1\) vanishes and the only remaining data are the even jets at \(1\) of orders two and four.
\subsubsection*{The order-eight test}
At \(q=e^{2\pi i/8}\) we have \(X=\sqrt2-2\). Write \(F(\sqrt2-2)=c+d\sqrt2\) with \(c,d\in\Z\). The unit \(1-2\sqrt2(c+d\sqrt2)\) has norm
\(1-8d+16d^2-8c^2=\pm1\), necessarily \(+1\) modulo eight. Hence \(d\equiv c\bmod2\). Reduction in \(\Z[\sqrt2]/2\) gives \(F'(0)\equiv F(0)\bmod2\). Equations \eqref{jetfive}--\eqref{F} yield
\begin{equation}
  B-380s\in120\Z\cap16\Z=240\Z. \label{eq:level8test}
\end{equation}

\subsubsection*{What torsion at level six forces}
Suppose \(\pi_6(v)^r\in D_6^0\) for some \(r>0\). The adjustment above preserves this condition. Each admissible block satisfies \(B_{a,b}(q)B_{a,b}(-q)=B_{a,b}(q^2)\), since \(a,b\) are odd and the normalizing exponent is even. At level six the logarithmic coefficient of degree two is visible at both signs. Apply the identity to the product representing the power and cancel \(r\) in characteristic zero. It gives
\[
 [z^2]\log v(-e^z)=3A=-w'(-4)=-8F(-4).
\]
Thus \(F(-4)=-45s\). Taylor expansion modulo \(16\) gives
\(F'(0)\equiv (F(0)-F(-4))/4=15s\bmod4\). Using \eqref{F} gives \(B\equiv220s\equiv380s\bmod32\), so
\begin{equation}
 B-380s\in120\Z\cap32\Z=480\Z. \label{eq:level6test}
\end{equation}
Every element of \(D_5^0\) passes \eqref{eq:level6test} after adjustment, by lifting to \(D_6^0\).

\subsubsection*{Sharpness}
For a block, expansion of \(\log(\sinh(x)/x)\) to degree four gives
\(A=(a^2-1)(b^2-1)/24\) and \(B=-(a^4-1)(b^4-1)/2880\).
The following elements have value one at \(\zeta\).
\[
\begin{array}{c|rrrr}
 & B_{11,7}& B_{13,11}&B_{17,7}/B_{13,7}& B_{17,11}\\\hline
 s&2&7&2&12\\
 (B-380s)/480&-27&-308&-97&-894
\end{array}
\]
The first three minors using column one are \(-427,-140,-1464\), of gcd one. Thus all integer pairs occur by Smith reduction. Detection proves sufficiency of \eqref{eq:level6test}. The element \(d(q^2)\) as in Proposition~\ref{transition} has coordinates \((28,-9723/2)\) by scaling the jets by \(4,16\). Its value at \(\zeta\) is one. By \eqref{eq:level8test} and \eqref{eq:level6test} the quotient is exactly of order two and receives zero from \(T_6\). This proves Proposition~\ref{transition}.
\end{proof}

\section{Computing upper bounds for the torsion depth}\label{B}

\begin{proposition}\label{algorithm}
Assume \(\varprojlim_i T_i=0\). There is an algorithm which on input \(n\ge2\) returns \(b(n)\ge n\) such that \(T_m\to T_n\) is zero for all \(m\ge b(n)\). Each successful finite certificate proves its bound independently of this assumption.
\end{proposition}

\begin{proof}
Proposition~\ref{compact} supplies the vanishing hypothesis for termination. A successful test certifies its bound even without this input. The algorithm works with \(\Mred_n=\{f\in R_n^\times:f(1)=1,\ f'(1)=0\}\), avoiding a membership test for the actual image \(V_n\).
Put \(L_*=\operatorname{lcm}(1,\ldots,n)\) and \(J=\sqrt{0}\subset R_n\). The polynomial \(\prod_{d\le n}\Phi_d\) generates \(J\), by monic division, and \(J^n=0\). In particular \(q^{L_*}-1\in J\). For any integer \(h\ge2\), the binomial theorem gives \(q^{L_*h(n-1)!}=1\bmod hR_n\) by extracting \(h(n-1)!/i\) in degree \(1\le i<n\). Thus cyclic reductions determine every projection modulo every \(h\), as used above.

\subsubsection*{A finite list for \(D_n^0\)}
For \(a,b>0\) with \((ab,L_*)=1\), allow common factors in the expression
\[
 b_n(a,b)=q^{-(a-1)(b-1)/2}[b]_{q^a}/[b]_q
 \quad\text{in }R_n\otimes\Q.
\]
It is well defined since \([b]_q\) is nonzero at all the indicated roots. It is symmetric in the two parameters by the rational identity. We claim \(D_n^0\) is generated by the grid obtained by taking the first \(n\) positive representatives of each invertible class modulo \(L_*\) in each variable.

Fix \(a\), and vary \(b=b_0+kL_*\). At \(q=\xi e^z\), with \(\xi\) of order at most \(n\), the constant value is fixed. Indeed use the expression with \(a,b\) interchanged. The phase at \(\xi\) is fixed since \(a\) is odd. After dividing the local series by its constant, the logarithmic coefficient of degree \(i\ge1\) is polynomial in \(k\) of degree at most \(i\). This follows by evaluating \([a]_{\xi^b e^{bz}}\) at a fixed \(\xi^b\) and adding the linear phase. All visible degrees are \(<n\). The Newton formula therefore expresses any value multiplicatively in terms of any \(n\) consecutive nodes, with integer weights summing to one. The binomial polynomials on integer differences are integer-valued even for negative differences. The weights recover every constant and every normalized jet, which detects equality over \(\Q\).

For each prime \(r\mid a\) we have \(r>n\), and at most \(n\) residues of the initial node modulo \(r\) are forbidden by coprimality with \(a\). Choose an allowed start simultaneously by the Chinese remainder theorem and make it positive. This proves that every \(b_n(a,b)\) belongs to \(D_n^0\), including those with \((a,b)>1\). Interpolate again in both variables without a coprimality restriction between them. Explicitly, on consecutive nodes \(k_0,\dots,k_0+n-1\) the weight of node \(k_0+j\) at \(k\) is
\[
 \sum_{i=j}^{n-1}(-1)^{i-j}\binom{i}{j}\binom{k-k_0}{i}.
\]
Thus the grid uses at most \(n^2\varphi(L_*)^2\) entries and can, if desired, be converted into a finite list of ordinary coprime blocks by the first construction. This proves the grid assertion. All operations on the grid use rational polynomial arithmetic, with integrality established by the first interpolation.
\subsubsection*{Computing the enlarged torsion group}
Use the real vector of additive coordinates \(\Lambda(f)\) on \(\Mred_n\) whose entries at each root \(\xi\) of order \(e\le n\) are \(\log|f(\xi)|\) and the real and imaginary parts of
\[
 [z^i]\log(f(\xi e^z)/f(\xi)),\qquad 1\le i<\lfloor n/e\rfloor .
\]
If \(\|\Lambda(f)\|_\infty\le1/4\), the sum of squares of the integral coefficients in each \(S_e\) is at most \(\exp(1/2)<2\). Normalization gives the monomial \(1\) at each order. At a first nonzero higher degree \(i\) the displayed coefficient is then \(\xi^i f^{(i)}(\xi)/i!\), an algebraic integer. Every conjugate has absolute value at most \(\sqrt2/4\), contradicting its nonzero integral norm. Thus \(f=1\).

\subsubsection*{Finite relations without real equality tests}
For a list of \(s\ge1\) units let \(r=\deg P_n\) and \(C\ge1\) bound the sums of absolute coefficients of the canonical representatives of the units and their inverses. Set \(B_*=[r(1+C^2)]^n\). This bounds every coordinate. Both values and their reciprocals have modulus at most \(C\), and before taking the logarithm the positive-degree normalized coefficients are bounded by \(C^2r^i\). Summing over the ordered compositions of \(i\) gives the bound.

If the images are real-linearly dependent, a nonzero integral relation exists with coefficients of absolute value at most
\[
 N=(1+8sB_*)^{s-1}+1.
\]
If no such relation exists, all \((N+1)^s\) sums with coefficients \(0,\ldots,N\) are distinct. Balls of radius \(1/8\) in the sup norm on their span are disjoint by separation. They lie in the ball of radius \(sNB_*+1/8\). The volume ratio is at most \((1+8sNB_*)^{s-1}<(N+1)^s\), a contradiction. Dimension zero is immediate.

Test all subsets by these bounded products in \(R_n\). Choose a maximal independent subset and one relation with it for each remaining vector. The relations span the rational kernel, as the coefficients of the new vectors are nonzero. Taking its intersection with the integral lattice by Smith reduction gives the exact relation module, since \(\Lambda\) is injective. For a test unit appended to a generator list, membership in the generated subgroup is equivalent to the last-coordinate image of this module being \(\Z\). Membership in its saturation is equivalent to that image being nonzero.

\subsubsection*{A box of integral representatives}
Consider the finite group \(\widetilde T_n=\Tor(\Mred_n/D_n^0)\). Here is an explicit enumeration that also proves finiteness. Use the grid just constructed as our list, put \(R=sB_*\), and choose an independent sublist spanning the same real subspace. By subtracting integer combinations of that sublist in logarithmic coordinates, each class in \(\widetilde T_n\) has a representative with \(\|\Lambda\|_\infty\le R\). In fact a positive multiple of its logarithm lies in the lattice of the grid.

For such a representative, the coefficients of \(f(\xi e^z)\) in visible degree \(i\) are bounded in modulus by \(3^R(1+2R)^i\), by the exponential series and the bound \(2R\) on the modulus of each logarithmic coefficient. The matrix from polynomial coefficients to jets scaled by \(i!\) has entries \(j^i\xi^j\), \(0\le j<r\), with \(j^0=1\). This square matrix is invertible by the root multiplicities. Its determinant is an algebraic integer whose conjugates differ by at most sign, since they permute rows. Its absolute value is at least one. Cramer's rule bounds every coefficient by
\[
 r!\ r^{n(r-1)}\,n!\,3^R(1+2R)^n .
\]
Enumerate integral polynomials in this box. Check normalization and the determinant \(\pm1\) of multiplication. Filter the units by the saturation test and identify duplicates by membership. This determines \(\widetilde T_n\) and every transition on these finite lists.
\subsubsection*{Termination}
For \(m=n,n+1,\dots\) test whether all representatives of \(\widetilde T_m\) reduce into \(D_n^0\). A positive test suffices because \(T_i\hookrightarrow\widetilde T_i\) naturally. To prove termination, lift a compatible tuple of enlarged torsion classes to elements of \(\Mred_i\). At each step the discrepancy in \(D_i^0\) can be corrected upstairs by the lifting lemma. The resulting compatible units give an element of \(V\), so the tuple belongs to \(\varprojlim T_i\). The hypothesis of Proposition~\ref{algorithm} makes this limit zero. If nonzero images persisted at fixed \(n\), the decreasing finite images would share a nonzero element. Compactness of the product of the finite sets of possible lifts gives a compatible tuple through it. This contradiction proves termination. Testing all larger \(m\) is unnecessary because the maps factor.
\end{proof}

\subsubsection*{Why the first successful test need not be optimal}
At level three every normalized finite unit has all values 1. This follows in \(S_2,S_3\) from the signed monomial test, using that units in \(\Z[\zeta_3]\) have modulus one. Hence \(\Mred_3=1+\Z(q-1)^2(q+1)\Phi_3\) in \(R_3\). The quadratic logarithmic coefficient ranges over \(6\Z\), and the blocks give \(24\Z\) by the degree-two formula in Appendix~A, using \((5,7),(5,11)\) for the gcd. Thus \(\widetilde T_3\simeq\Z/4\Z\).

At level four, the fourth-root values are likewise 1 using \(\Z[i]\). For an element in the saturation of \(D_4^0\) the odd logarithmic coefficients at the two signs vanish where visible, by taking a power. Its difference from 1 is divisible by \((q-1)^2(q+1)^2\Phi_3\Phi_4\). The quadratic coefficient therefore lies in \(24\Z\), and it determines all remaining jets. The same two blocks realize that lattice. Hence \(\widetilde T_4=0\). The argument applies to every actual global projection at four by symmetry, so already \(V_4=D_4^0\) and \(V_3=D_3^0\). Thus the enlarged procedure at three returns four, whereas the identity on \(T_3\) is already zero.

\subsubsection*{Scope of the bound}
Proposition~\ref{compact} guarantees termination. The resulting upper bound need not be sharp, and the enumeration may be large. The search does not determine the minimum \(m(n)\) in general.

\bigskip
\noindent\textsc{Rejnaldo Narkaj}

\begin{thebibliography}{Units}
\bibitem[BG]{BG} T. Bouis and Q. Gazda, \emph{The cyclosyntomic regulator of a number field}, \href{https://arxiv.org/abs/2602.21894}{arXiv:2602.21894} (2026).
\bibitem[BBDS]{BBDS} D. Bullach, D. Burns, A. Daoud and S. Seo,
\emph{On Euler systems and a conjecture of Coleman},
\href{https://dominikbullach.github.io/coleman.pdf}{authors' manuscript}, \href{https://kclpure.kcl.ac.uk/portal/en/publications/on-euler-systems-and-a-conjecture-of-coleman/}{Amer. J. Math., to appear}.
\bibitem[BF]{BF} D. Burns and M. Flach,
\href{https://doi.org/10.4171/DMS/4/4}{\emph{On the equivariant Tamagawa number conjecture for Tate motives, Part II}},
Doc. Math., Extra Volume Coates (2006), 133--163.
\bibitem[BS]{BS} D. Burns and S. Seo,
\href{https://doi.org/10.1007/s11856-021-2098-0}{\emph{On circular distributions and a conjecture of Coleman}},
Israel J. Math. \textbf{241} (2021), 343--393.
For the conventions see \href{https://arxiv.org/abs/1906.00312v1}{arXiv:1906.00312v1}.
\bibitem[Col]{Col} R. F. Coleman,
\href{https://doi.org/10.1007/BF01390028}{\emph{Division values in local fields}},
Invent. Math. \textbf{53} (1979), 91--116.
\bibitem[DN]{DN} R. de Jeu and T. Navilarekallu,
\href{https://doi.org/10.5802/aif.2989}{\emph{\'Etale cohomology, cofinite generation, and \(p\)-adic \(L\)-functions}},
Ann. Inst. Fourier (Grenoble) \textbf{65} (2015), 2331--2383.
\bibitem[FGP]{FGP} P. Faccin, W. A. de Graaf and W. Plesken,
\href{https://doi.org/10.1016/j.jalgebra.2012.09.031}{\emph{Computing generators of the unit group of an integral abelian group ring}},
J. Algebra \textbf{373} (2013), 441--452.
\bibitem[Fr]{Franz} W. Franz, \href{https://doi.org/10.1515/crll.1935.173.245}{\emph{Über die Torsion einer Überdeckung}}, J. Reine Angew. Math. \textbf{173} (1935), 245--254.
\bibitem[GSWZ]{GSWZ} S. Garoufalidis, P. Scholze, C. Wheeler and D. Zagier, \emph{The Habiro ring of a number field}, \href{https://arxiv.org/abs/2412.04241v2}{arXiv:2412.04241v2} (2025).
\bibitem[Gr]{Gr} R. Greenberg,
\href{https://doi.org/10.1017/S0027763000020250}{\emph{On \(p\)-adic Artin \(L\)-functions}},
Nagoya Math. J. \textbf{89} (1983), 77--87.
\bibitem[G]{G} C. Greither,
\href{https://doi.org/10.5802/aif.1299}{\emph{Class groups of abelian fields, and the main conjecture}},
Ann. Inst. Fourier (Grenoble) \textbf{42} (1992), 449--499.
\bibitem[H]{H} K. Habiro,
\href{https://doi.org/10.2977/PRIMS/1145475444}{\emph{Cyclotomic completions of polynomial rings}},
Publ. Res. Inst. Math. Sci. \textbf{40} (2004), 1127--1146.
\bibitem[Hoe]{Hoe} K. Hoechsmann,
\href{https://doi.org/10.1007/BF02567067}{\emph{Constructing units in commutative group rings}},
Manuscripta Math. \textbf{75} (1992), 5--23.
\bibitem[Kol]{Kol} V. A. Kolyvagin,
\emph{Euler systems}, in P. Cartier et al. (eds.),
\emph{The Grothendieck Festschrift}, Vol.~II, Progr. Math. \textbf{87},
Birkh\"auser, Boston, 1990, 435--483.
\href{https://doi.org/10.1007/978-0-8176-4575-5_11}{Reprinted in 2007}.
\bibitem[K]{K} M. Kolster,
\emph{Cohomological version of the Lichtenbaum conjecture at the prime 2},
Appendix A to J. Rognes and C. Weibel,
\href{https://doi.org/10.1090/S0894-0347-99-00317-3}{\emph{Two-primary algebraic \(K\)-theory of rings of integers in number fields}},
J. Amer. Math. Soc. \textbf{13} (2000), 1--54.
\bibitem[Lg]{Lg} S. Lang,
\href{https://doi.org/10.1007/978-1-4612-0987-4}{\emph{Cyclotomic Fields I and II}},
combined 2nd ed., Grad. Texts in Math. \textbf{121},
Springer-Verlag, New York, 1990.
\bibitem[Lu]{Lu} W. L\"uck,
\href{https://www.math.uni-bonn.de/people/lueck/data/ictp.pdf}{\emph{A basic introduction to surgery theory}},
lecture notes, 27 October 2004, Lemma~2.39, p.~46.
\bibitem[MS]{MS} Z. Marciniak and S. K. Sehgal,
\href{https://doi.org/10.1515/jgth.2005.8.6.777}{\emph{Generic units in abelian group rings}},
J. Group Theory \textbf{8} (2005), 777--799.
\bibitem[Mi]{Mi} J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/CFTc.pdf}{\emph{Class field theory}},
course notes, version 4.03 (2020).
\bibitem[Units]{Units} R. Narkaj, \emph{Units in the integral Habiro ring}, companion manuscript.
\bibitem[Neu]{Neu} J. Neukirch,
\href{https://doi.org/10.1007/978-3-662-03983-0}{\emph{Algebraic Number Theory}},
translated by N. Schappacher, Grundlehren Math. Wiss. \textbf{322},
Springer-Verlag, Berlin, 1999.
\bibitem[Rub]{Rub} K. Rubin,
\emph{The main conjecture}, appendix to S. Lang,
\href{https://doi.org/10.1007/978-1-4612-0987-4}{\emph{Cyclotomic Fields I and II}},
combined 2nd ed., Grad. Texts in Math. \textbf{121},
Springer-Verlag, New York, 1990, 397--419.
\bibitem[Sh]{Sh} R. Sharifi,
\href{https://www.math.ucla.edu/~sharifi/notes/iwasawa.pdf}{\emph{Iwasawa theory}},
lecture notes.
\bibitem[S]{S} E. Specker, \emph{Additive Gruppen von Folgen ganzer Zahlen},
Portugal. Math. \textbf{9} (1950), 131--140.
\bibitem[Sin]{Sin} W. Sinnott,
\href{https://doi.org/10.1007/BF01389158}{\emph{On the Stickelberger ideal and the circular units of an abelian field}},
Invent. Math. \textbf{62} (1980), 181--234.
\bibitem[Wa]{Wa} L. C. Washington,
\href{https://doi.org/10.1007/978-1-4612-1934-7}{\emph{Introduction to Cyclotomic Fields}},
2nd ed., Grad. Texts in Math. \textbf{83},
Springer-Verlag, New York, 1997.
\bibitem[W]{W} A. Wiles,
\href{https://doi.org/10.2307/1971468}{\emph{The Iwasawa conjecture for totally real fields}},
Ann. of Math. (2) \textbf{131} (1990), 493--540.
\end{thebibliography}
\end{document}